\documentclass[11pt]{amsart}
\usepackage{amssymb,amsmath}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{caption}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,positioning,calc,patterns}
\usepackage{hyperref}
\hypersetup{pdftitle={Xia's equations for the Higman-McLaughlin (1961) conjecture: exact solution counts when the norm equation is replaced by its sum}, pdfauthor={Dave Goel}}
\hypersetup{colorlinks,linkcolor=black,citecolor=black,urlcolor=blue}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{mainthm}{Theorem}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\F}{\mathbb{F}}
\newcommand{\hy}{\widehat{y}}

\newcommand{\Nm}{\operatorname{N}}
\newcommand{\ord}{\operatorname{ord}}

\title[Xia's equations for the Higman--McLaughlin (1961) conjecture]{Xia's equations for the Higman--McLaughlin (1961) conjecture: exact solution counts when the norm equation is replaced by its sum}
\author{Dave Goel}
\thanks{\raggedright Expanded version, with further results~\cite{expanded}: \url{https://doi.org/10.5281/zenodo.23609692}\spacefactor3000\relax}%
\thanks{\raggedright The Lean proof: \url{https://github.com/david44hello/paper_higman-mclaughlin-1961-xia-equations/tree/v3.71}\spacefactor3000\relax}%
\date{First version: November 4, 2026. This version: November 23, 2026}

\begin{document}

\begin{abstract}
Every known finite flag-transitive projective plane is Desarguesian, and it is an old conjecture, first mentioned by Higman and
McLaughlin in 1961, that there are no others. By theorems of Kantor and of Thas and Zagier, a counterexample of order $n$ would force $p=n^2+n+1$ to be prime and make the subgroup of order $n+1$ of $\F_p^\times$
a planar difference set. Then $n\equiv8\pmod{24}$, and from the difference set Xia derived a further necessary condition: a system
of polynomial equations over a field of characteristic $3$ has a solution. The system consists of a
Frobenius relation, a norm equation, an autocorrelation equation and a doubling equation, and Xia conjectured that it has no solution for $n>8$. We completely solve the norm-free system, obtained
by replacing the norm equation by its sum over all indices: for every $n\equiv8\pmod{24}$ and every even divisor $\sigma$ of $n$ (the
shift in the Frobenius relation), the resulting system has
exactly $4\prod_i(3^{L_i}-1)$ solutions, where the $L_i$ are the lengths of explicit Frobenius orbits on roots of unity. So any
proof of Xia's conjecture must use the norm equation itself. For $\sigma=2$ we show that, once the Fourier transform of the unknowns
is fixed on the $(n/2)$-th roots of unity, the norm equation becomes two conditions, each involving only one eigenspace of an involution of
the remaining parameters. For $n=2^e$ with $e\ge5$ odd the two conditions are not independent: the remaining parameters lie on a conic. Xia's system with $\sigma=2$ has at most
$16\,(4/3)^{b}\,3^{n/8}$ solutions ($b\ge0$ is an explicit integer, $b=0$ when $16\mid n$), and at most $16(3^{n/8}-1)$ when $n=2^e$ with $e\ge5$ odd. For $8\mid n$, the analogous exact count, $4\prod_i(r^{L_i}-1)$, holds for the norm-free versions of
Xia's systems in every characteristic $r$ with $r\nmid pn$ and $r\not\equiv-1$ modulo the $2$-part of $n$. Both conjectures remain open. Every result that this paper proves has also been proved in the Lean~4 proof assistant, where Proposition~6.1 assumes Xia's Proposition~1.2.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A projective plane is \emph{flag-transitive} if its collineation group acts transitively on the incident point--line pairs. The
Desarguesian planes $\mathrm{PG}(2,q)$ are flag-transitive, and it is an old conjecture, first mentioned by Higman and McLaughlin
\cite{HigmanMcLaughlin1961} in 1961 (see \cite[p.~174]{TZ}), that among the finite planes there are no others. We call this the Higman--McLaughlin (1961) conjecture. It is still open. A \emph{counterexample} would be a non-Desarguesian finite flag-transitive plane.
Kantor \cite[Theorem~A]{Kantor} showed, using the classification of finite simple groups, that a finite flag-transitive plane of
order $n$ is Desarguesian, or else its collineation group is a Frobenius group of odd order $(n^2+n+1)(n+1)$ and $p=n^2+n+1$ is
prime. In the second case (Thas and Zagier
\cite[Proposition~2.1, Theorem~2.4]{TZ}) the plane is the development of the subgroup $H$ of order $n+1$ of $\F_p^\times$: its lines are the translates $H+x$ with $x\in\F_p$. So the question is whether $H$ can be a planar difference set, that is, whether
every non-zero element of $\F_p$ can be written as a difference $h-h'$ of two elements of $H$ in exactly one way. For $n=2$ ($H=\{1,2,4\}$ in $\F_7$) and $n=8$ it can,
and the planes are $\mathrm{PG}(2,2)$ and $\mathrm{PG}(2,8)$. In a counterexample, $8\mid n$ (Jungnickel and Vedder \cite{JungnickelVedder1984}; also Feit \cite{Feit1990}); every divisor
of $n$ lies in $H$ (Feit \cite{Feit1990}; see also \cite[p.~175]{TZ}); $n\equiv2\pmod3$ (\cite[p.~189]{TZ}, \cite[Lemma~4.1]{Xia});
and $n\ge2\cdot10^{11}$ (\cite[Appendix]{TZ}). K.~Thas \cite{KThas2003} gave an elementary proof of the divisor condition.

For the orders $n=2^e$ the published non-existence proofs of Feit \cite{Feit1990} and of Ho and Pott \cite{HoPott1990} use a result of Gordon, Mills and
Welch \cite{GMW1962} beyond the hypotheses under which it is proved. For Feit's argument (in the proof of \cite[Theorem~A]{Feit1990}) this is pointed out by Thas and Zagier
\cite[Remark~1.2]{TZ}. Ho and Pott state in \cite[Theorem~2.2]{HoPott1990} that for every cyclic projective plane of order
$\ell^k$ ($\ell$ prime) the multipliers are the powers of $\ell$, and use this in the proof of their Lemma~3.1(2). Gordon, Mills
and Welch \cite[Theorem~5]{GMW1962} prove this statement only for the difference sets that they construct, a class that includes
the Singer difference sets. So the orders $n=2^e$ with $p$ prime and $n\ge2\cdot10^{11}$ appear to remain open. If $p=2^{2e}+2^e+1$ is prime, $e$ is a power of $3$: if $e=3^km$ with $m>1$ and $3\nmid m$, then $2^{2\cdot3^k}+2^{3^k}+1$ is a proper divisor of $p$. Hence $e\ge3^8$, as $n\ge2\cdot10^{11}$ and $p$ has a prime factor below $3\cdot10^5$ for $e=3^4,\dots,3^7$. Our results do not exclude any of these orders.

Xia \cite[Theorem~1.3(b)]{Xia} derived a necessary condition from the Gauss periods of $H$. If a counterexample of order $n>8$ exists, then $n\equiv8\pmod{24}$, and for some even
divisor $\sigma$ of $n$ the system \eqref{eq:xia12} below, in $n$ unknowns $y_0,\dots,y_{n-1}$ from
$\F_{3^{n/\sigma}}$ (subscripts modulo $n$), has a solution: the reductions of $n$ times these periods (Remark~\ref{rem:gauss}). Its four lines are a Frobenius relation (L1) with shift~$\sigma$, a norm equation (L2), an autocorrelation equation (L3)
and a doubling equation (L4):
\begin{equation}\label{eq:xia12}
\begin{aligned}
&\text{(L1)}\quad y_{s+\sigma}=y_s^3, && s=0,1,\dots,n-1,\\
&\text{(L2)}\quad y_s\,y_{s+n/2}=-1, && s=0,1,\dots,n/2-1,\\
&\text{(L3)}\quad \textstyle\sum_{t=0}^{n-1}y_t\,y_{s+t}=0, && s=0,1,\dots,n/2-1,\\
&\text{(L4)}\quad \textstyle\sum_{t=0}^{n-1}(-1)^t y_t\,y_{2s-t}=\bigl(y_s+y_{s+n/2}\bigr)\sum_{t=0}^{n-1}(-1)^t y_t, && s=0,1,\dots,n/2-1.
\end{aligned}
\end{equation}
Xia conjectured, already in the first arXiv version of \cite{Xia} (2017), that for $n>8$ with $n\equiv8\pmod{24}$ the system has no solution for any even $\sigma\mid n$ \cite[Conjecture~5.2]{Xia}. We call \eqref{eq:xia12} Xia's system and this conjecture Xia's conjecture. Xia reports
that it holds for $n=32$ \cite[Section~5]{Xia}. Figure~\ref{fig:chain} shows the chain of reductions from a counterexample to Xia's system, and where the results of this paper sit in it.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  chainbox/.style={draw, rounded corners=2pt, align=flush center, text width=6.0cm, inner sep=4pt},
  ours/.style={chainbox, very thick},
  note/.style={align=flush left, text width=6.6cm, inner sep=2pt},
  opennote/.style={note, draw, dashed, inner sep=4pt},
  imp/.style={-{Implies}, double, double distance=1.6pt, shorten >=1pt, shorten <=1pt}
]
\node[chainbox] (P) at (0,0) {A non-Desarguesian finite flag-transitive projective plane of order $n$ (hypothetical)};
\node[chainbox, below=1.25cm of P] (D) {$p=n^2+n+1$ is prime, and the subgroup $H$ of order $n+1$ of $\F_p^\times$ is a planar difference set};
\node[chainbox, below=1.25cm of D] (X) {$n\equiv8\pmod{24}$, and Xia's system (L1)--(L4) has a solution for some even $\sigma\mid n$};
\node[ours, below=1.25cm of X] (N) {The norm-free system, (L1), (L3), (L4) and the sum of (L2) over $s$, has a solution};
\draw[imp] (P) -- node[right=3pt, align=left] {Kantor \cite[Theorem~A]{Kantor};\\ Thas and Zagier \cite[Proposition~2.1, Theorem~2.4]{TZ}} (D);
\draw[imp] (D) -- node[right=3pt] {Xia \cite[Theorem~1.3(b)]{Xia}} (X);
\draw[imp] (X) -- node[right=3pt] {sum of (L2) over $s$} (N);
\node[opennote, right=0.5cm of P] (Pn) {Open: the Higman--McLaughlin conjecture says that no such plane exists.};
\node[note, right=0.5cm of D] (Dn) {Known: $8\mid n$, $n\equiv2\pmod3$, every divisor of $n$ lies in $H$, and $n\ge2\cdot10^{11}$.};
\node[opennote, right=0.5cm of X] (Xn) {Open: Xia's conjecture says that there is no solution for $n>8$.}; \node[note, below=3pt of Xn] (Xb) {This paper, for $\sigma=2$: an upper bound for the number of solutions (Theorem~\ref{thm:B}).};
\node[note, right=0.5cm of N] (Nn) {This paper: true for every even $\sigma\mid n$, and the solutions are counted exactly (Theorem~\ref{thm:A}).};
\end{tikzpicture}
\caption{The known chain of reductions, and where the results of this paper sit. The first three boxes concern a hypothetical plane of order $n$; the last holds for every $n\equiv8\pmod{24}$ (Theorem~\ref{thm:A}). Each double
arrow is an implication for such a plane: the first two are proved in the cited works, and the last one sums (L2) over $s$. Dashed frames mark the two open conjectures, and the thick frame the condition that this paper proves.
}\label{fig:chain}
\end{figure}

\begin{table}[b]
\caption{The best results before this paper, and the new results. Here $2^a$ is the $2$-part of $n$, the $L_i$ are lengths of explicit
Frobenius orbits on roots of unity, and $\sigma_r$ is Xia's shift in characteristic $r$ (Theorems~\ref{thm:A}--\ref{thm:C}
below).}\label{tab:results}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.36\textwidth} >{\raggedright\arraybackslash}p{0.56\textwidth}}
\hline
Best result before this paper & New result\\
\hline
No count; Xia's heuristic compares $n$ unknowns with $5n/2$ equations \cite[Section~5]{Xia} & The norm-free system, for every even divisor $\sigma$ of every $n$ with \mbox{$8\mid n$} and \mbox{$3\nmid n$}, in particular every \mbox{$n\equiv8\pmod{24}$}: exactly $4\prod_i(3^{L_i}-1)$ solutions, always at least
one (Theorem~\ref{thm:A})\\[3pt]
No solution for $n=32$, reported in \cite[Section~5]{Xia}; no published bound for
larger $n$ & Xia's system, $\sigma=2$: at most $16(3^{n/8}-1)$ solutions for $n=2^e$, $e\ge5$ odd, and at most $16\,(4/3)^{b}\,3^{n/8}$ for
every $n\equiv8\pmod{24}$, where $b$ is the number of case-B blocks (defined before Theorem~\ref{thm:B}), $b=0$ when $16\mid n$ (Theorem~\ref{thm:B})\\[3pt]
No count; the systems exist \cite[Theorem~3.4]{Xia}, and Xia's shift satisfies a sign condition \cite[Lemma~3.5]{Xia} & For \mbox{$8\mid n$}, the norm-free systems in characteristic \mbox{$r\nmid pn$}, \mbox{$r\not\equiv-1\pmod{2^a}$}: exactly \mbox{$4\prod_i(r^{L_i}-1)$} solutions for Xia's shift $\sigma_r$, none for a shift of the other parity
(Theorem~\ref{thm:C})\\
\hline
\end{tabular}
\end{table}

Our results separate what the norm equation contributes from what the other three equations force. Summing
$y_s\,y_{s+n/2}=-1$ over all $s\in\mathbb{Z}/n$ gives $R(n/2)=-n$, where $R(s):=\sum_ty_t\,y_{t+s}$ is the
periodic autocorrelation of $y$. As $n\equiv2\pmod3$, $-n=1$ in $\F_3$. We call the system (L1), (L3), $R(n/2)=1$, (L4), for
$y\in\F_{3^{n/\sigma}}^{\,n}$, the \emph{norm-free system with shift $\sigma$}, and for $\sigma=2$
simply the \emph{norm-free system}. It makes sense for every even $n$.
Every solution of Xia's system solves the norm-free system with the same $\sigma$, and for $\sigma=2$ the solutions of Xia's system are exactly those of the
norm-free system that satisfy two norm conditions, $\Nm(y_0)=\Nm(y_1)=-1$, where $\Nm(x)=x^{1+3^{n/4}}$ is the norm from $\F_{3^{n/2}}$ to $\F_{3^{n/4}}$ (Section~\ref{sec:xia}). For $\sigma=2$, fix the values of the Fourier transform of $y$ on the $(n/2)$-th roots of unity (the \emph{lower layers}). The solutions of the norm-free system with these values form a \emph{fibre}, and Theorem~\ref{thm:B} places it in an $\F_3$-vector space $V$ with an involution $T$ whose eigenspaces are $V_+$ and $V_-$. Table~\ref{tab:results} and Figure~\ref{fig:beforeafter} compare
our results with earlier work.

\begin{figure}[tp]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  box/.style={draw, rounded corners=2pt, align=flush center, text width=7.3cm, inner sep=4pt},
  sysbox/.style={box, minimum height=1.75cm},
  openbox/.style={draw, dashed, align=flush center, text width=7.3cm, inner sep=4pt},
  imp/.style={-{Implies}, double, double distance=1.6pt, shorten >=1pt, shorten <=1pt},
  axis/.style={-{Stealth[length=4pt]}, thin, black!70},
  testA/.style={densely dashed, very thick, red!70!black},
  testB/.style={densely dashed, very thick, blue!70!black},
  crossing/.style={circle, draw=black, fill=white, inner sep=0pt, minimum size=4.2pt}
]
\node[font=\small\bfseries] (Lh) at (3.9,0) {Known before};
\node[box, below=0.25cm of Lh] (Lp) {A non-Desarguesian flag-transitive plane\\ of order $n>8$ (hypothetical)};
\node[sysbox, below=0.75cm of Lp] (Ls) {Xia's system, for some even $\sigma$:\\ (L1) Frobenius, (L2) norm,\\ (L3) autocorrelation, (L4) doubling};
\draw[imp] (Lp) -- node[right=2pt] {Xia \cite[Theorem~1.3(b)]{Xia}} (Ls);
\begin{scope}[shift={($(Ls.south)+(0,-2.2)$)}]
  \fill[black!8] plot[smooth cycle, tension=0.8]
    coordinates {(-2.1,0.2) (-1.2,1.15) (0.3,0.95) (1.9,1.2) (2.3,0.1) (1.2,-1.05) (-0.4,-0.8) (-1.7,-1.1)};
  \draw[pattern=north east lines, pattern color=black!45] plot[smooth cycle, tension=0.8]
    coordinates {(-2.1,0.2) (-1.2,1.15) (0.3,0.95) (1.9,1.2) (2.3,0.1) (1.2,-1.05) (-0.4,-0.8) (-1.7,-1.1)};
  \node[fill=white, inner sep=2pt, font=\large] at (0,0.05) {?};
  \node[align=flush center, anchor=north] at (0,-1.45) {its solutions: no count, no structure;\\ none for $n=32$ \cite[Section~5]{Xia}};
\end{scope}
\node[openbox, anchor=north] (Lo) at ($(Ls.south)+(0,-5.25)$) {Xia's conjecture \cite[Conjecture~5.2]{Xia}: no\\ solution for $n>8$. It is open, and so\\ is the Higman--McLaughlin (1961) conjecture.};
\draw[black!40] (8.25,-0.2) -- (8.25,-10.9);
\node[font=\small\bfseries] (Rh) at (12.6,0) {Known after this paper};
\node[box, below=0.25cm of Rh] (Rp) {Xia's system (L1)--(L4): a plane gives\\ a solution; the converse is not claimed};
\node[sysbox, below=0.75cm of Rp, fill=green!12, draw=green!45!black] (Rs) {Norm-free system: (L2) replaced by\\ its sum $R(n/2)=1$. Exactly $4\prod_i(3^{L_i}-1)$\\ solutions, always at least one, for every\\ even divisor $\sigma$ of $n$ (Theorem~\ref{thm:A})};
\draw[imp] (Rp) -- node[right=2pt] {each solution also solves} (Rs);
\begin{scope}[shift={($(Rs.south)+(0,-2.2)$)}]
  \draw[axis] (-3.1,0) -- (3.2,0) node[right, black] {$V_+$};
  \draw[axis] (0,-1.4) -- (0,1.5) node[above, black] {$V_-$};
  \draw[thick, green!45!black] (0,0) ellipse (2.2cm and 1.1cm);
  \node[font=\scriptsize, text=green!45!black, anchor=north west, inner sep=1pt] at (2.3,-0.12) {fibre};
  \draw[testA] (-1.4,-1.35) -- (-1.4,1.35);
  \draw[testA] (1.4,-1.35) -- (1.4,1.35);
  \draw[testB] (-3.4,0.6) -- (2.9,0.6);
  \draw[testB] (-3.4,-0.6) -- (2.9,-0.6);
  \node[anchor=south, fill=white, inner sep=0.5pt, font=\scriptsize, text=red!70!black] at (1.4,1.35) {$\Nm(y_0)=-1$};
  \node[anchor=south west, fill=white, inner sep=0.5pt, font=\scriptsize, text=blue!70!black] at (-3.4,0.62) {$\Nm(y_1)=-1$};
  \foreach \sx in {-1,1} \foreach \sy in {-1,1} \node[crossing] at (1.4*\sx,0.6*\sy) {};
  \node[align=flush center, anchor=north] at (0,-1.45) {one fibre for $\sigma=2$ (lower layers fixed):\\ $\Nm(y_0)$ depends only on $V_+$, and $\Nm(y_1)$ only on $V_-$;\\ at most $4$ solutions of Xia's system (Theorem~\ref{thm:B})};
\end{scope}
\node[openbox, anchor=north] (Ro) at ($(Rs.south)+(0,-5.25)$) {Still open: does Xia's system have a solution\\ for some $n>8$? The Higman--McLaughlin\\ (1961) conjecture stays open too.};
\end{tikzpicture}
\caption{Xia's system before and after this paper. Left: a plane gives a solution of Xia's system (one-way arrow); the
solutions were not classified. Right: with the norm equation replaced by its sum $R(n/2)=1$, the solutions are counted exactly
(Theorem~\ref{thm:A}); for $\sigma=2$ each of the two norm conditions depends on one eigenspace of an involution $T$, and each fibre contains at most $4$ solutions of Xia's system (Theorem~\ref{thm:B}). The right picture is a schematic of one fibre (the
closed curve) inside $V=V_+\oplus V_-$. The dashed vertical lines mark where $\Nm(y_0)=-1$ (at most two values of the
$V_+$-component), and the dashed horizontal lines where $\Nm(y_1)=-1$ (at most two values of the $V_-$-component). A solution
of Xia's system would be a crossing on the curve. Whether one exists for some $n>8$ is open, so the
crossings (circles) are drawn off the curve. The involution $T$ fixes $V_+$ and negates $V_-$; the crossings on the curve, if there are any, form one orbit of the group generated by $T$ and $v\mapsto-v$.}\label{fig:beforeafter}
\end{figure}

To state the results, write $n=2^a n_{\mathrm{odd}}$ with $a\ge3$, $n_{\mathrm{odd}}$ odd and $3\nmid n$, and let $\mu_n$ be the
group of $n$-th roots of unity in an algebraic closure of $\F_3$. The elements of $\mu_n$ whose order has a given $2$-part form a \emph{layer}. The map $\xi\mapsto\xi^3$ permutes the \emph{top layer}, the layer of $2$-part $2^a$; its orbits there come in pairs $\{O,O^{-1}\}$ with $O\ne O^{-1}$, and for each pair
$i\in I$ ($I$ indexes the pairs) we write $L_i$ for the common length of $O$ and $O^{-1}$, so that $\sum_{i\in I}L_i=n/4$. For $y\in\F_{3^{n/\sigma}}^{\,n}$ put
$\hy(\xi):=\sum_ty_t\xi^t$ ($\xi\in\mu_n$).

\begin{mainthm}\label{thm:A}
Let $8\mid n$ and $3\nmid n$. For every even divisor $\sigma$ of $n$, the norm-free system with shift $\sigma$
(Definition~\ref{def:normfree}) has exactly
\[
4\prod_{i\in I}\bigl(3^{L_i}-1\bigr)
\]
solutions. In particular it always has a solution. For an odd divisor $\sigma$ of $n$, the norm-free system with shift $\sigma$ has no solution.
For $n\equiv8\pmod{24}$ every solution of Xia's system solves the norm-free system with the same $\sigma$, so any proof that
Xia's system has no solution must use the norm equation itself, beyond its consequence $R(n/2)=1$.
\end{mainthm}

Xia also conjectured that such systems have no solution ``even after deleting some equations'' \cite[Section~1]{Xia}. Without the norm
equation, the system has the trivial solution $y=0$. Theorem~\ref{thm:A} says more: replacing the norm equation by its consequence
$R(n/2)=1$, which excludes $y=0$, still leaves solutions. Hence Xia's statement cannot extend to deleting the norm equation, even with $y=0$ excluded. Xia's numbered conjectures are not
affected: Conjecture~5.2 keeps all four lines of \eqref{eq:xia12}, and Conjecture~5.4 deletes the Frobenius relation
(L1), not the norm equation (L2).

The proof of Theorem~\ref{thm:A} (Section~\ref{sec:normfree}, with Proposition~\ref{prop:allsigma} for $\sigma\ne2$) works in the Fourier coordinates of Proposition~\ref{prop:fourier}, in which the equations of the norm-free system take the form of the Frobenius, reflection and
product laws for Gauss sums (Remark~\ref{rem:gauss}), and it constructs every solution layer by layer (Figure~\ref{fig:layers} shows the layers for $n=80$). The construction is not a free choice of parameters: when $n_{\mathrm{odd}}>1$
the values of $\hy$ on the top layer (the \emph{top data}) must be compatible with the bottom
layer $\mu_{n_{\mathrm{odd}}}$. The key observation is that the quotient $\hy'/\hy$ of the Fourier transforms of two solutions
satisfies homogeneous versions of these laws. Hence the set of solutions is either empty or a \emph{torsor} under the finite group
$K_n$ of functions that satisfy the homogeneous laws ($K_n$ acts on it by multiplication, freely and transitively), and in the second case it has exactly
$|K_n|$ elements. We compute $|K_n|=4\prod_{i\in I}(3^{L_i}-1)$ with a surjective homomorphism from the group of homogeneous top data onto a
finite group attached to the bottom layer; the same surjectivity gives top data that are compatible with the bottom layer,
so the set is not empty. For $n=2^e$ every solution is given by one parameter and two signs (Theorem~\ref{thm:lemma8}).

Theorem~\ref{thm:B} concerns $\sigma=2$. Xia's proof fixes $\sigma$ for each $n$ ($n/\sigma$ is the order of $3$ in $\F_p^\times/H$), and we call it the $\sigma$ of $n$ (Section~\ref{sec:xia}). It is $2$ when $n=2^e\ge8$ with $p$ prime (Lemma~\ref{lem:sigma2}) and $10$ for $n=80$. To state the bound,
note that $\xi\mapsto-\xi$ permutes the orbits of $\xi\mapsto\xi^3$ on the top layer. We group these orbits into \emph{blocks} (Figure~\ref{fig:layers}):
a pair $\{O,O^{-1}\}$ is a block of \emph{case A} if $-O=O$ and of \emph{case B} if $-O=O^{-1}$, and every other orbit lies in a
block $\{O,O^{-1},-O,-O^{-1}\}$ of \emph{case C}. We write $\mathcal A$, $\mathcal B$, $\mathcal C$ for the sets of blocks of each
case and $b:=|\mathcal B|$. In cases A and B the length $L$ of $O$ is even, and we put $q_O:=3^{L/2}$. Case B occurs only when
$a=3$, so $b=0$ when $16\mid n$ (Theorem~\ref{thm:8e}(b)).

\begin{mainthm}\label{thm:B}
Let $n\equiv8\pmod{24}$ and $\sigma=2$. The substitution $y\mapsto y^{(u)}$, $y^{(u)}_t:=y_{ut}$ with $u:=1+n/2$, is an
involution of the solution set of the norm-free system. Fix the values of $\hy$ on $\mu_{n/2}$, the lower layers (all of $\mu_n$ except the top
layer); the solutions with these values form a \emph{fibre}. Its points are given by top data in an explicit $\F_3$-vector
space $V$ attached to the fibre. This space is the direct sum of the block parameter spaces of Section~\ref{sec:8e}. The substitution acts on the points of the fibre as an $\F_3$-linear involution $T$ of $V$ with eigenspaces $V_+$ and $V_-$ (Theorem~\ref{thm:8e}(c),(d)). For $n=2^e$ with $e\ge5$, the space $V$ is $\{x\in\F_{3^{n/2}}:x^{3^{n/4}}=-x\}$, a point of the fibre is given by $x=\hy(\xi_0)$ for a fixed $\xi_0$ of order $n$, and $T(x)=\xi_0^{n/4}x^{3^{n/8}}$ (Theorem~\ref{thm:decoupling}). On each fibre,
$y_0$ is an injective function of the $V_+$-component alone and $y_1$ an injective function of the $V_-$-component alone, so the condition
$\Nm(y_0)=-1$ involves only $V_+$ and $\Nm(y_1)=-1$ only $V_-$. Each fibre
contains at most $4$ solutions of Xia's system, and Xia's system has at most
\[
16\prod_{\mathcal A}(q_O-1)\prod_{\mathcal B}(q_O+1)\prod_{\mathcal C}(3^{L}-1)\ \le\ 16\,(4/3)^{b}\,3^{n/8}
\]
solutions, where the products run over the blocks of each case and $L$ is the length of an orbit in the block
(Section~\ref{sec:8e}). For $n=2^e$
with $e\ge5$ odd this bound is $16(3^{n/8}-1)$, compared with the $4(3^{n/4}-1)$ solutions of the norm-free system.
\end{mainthm}

Theorem~\ref{thm:B} is Theorem~\ref{thm:8e} with Corollary~\ref{cor:8e}; for $n=2^e$ with $e\ge5$ it is Theorem~\ref{thm:decoupling} with
Corollary~\ref{cor:decoupling}. It bears on a counterexample of order $n$ only when the $\sigma$ of $n$ is $2$. The bound of $4$ solutions per fibre is elementary. In $y_t=n^{-1}\sum_{\xi\in\mu_n}\hy(\xi)\xi^{-t}$, we call the sum over the lower layers the \emph{lower-layer part} of $y_t$ and the sum over the top layer its \emph{top-layer part} (Remark~\ref{rem:decouple}). On a fibre the lower-layer parts of $y_0$ and $y_1$ are constant, and $\Nm(y_j)$ is the square of the lower-layer part of $y_j$ minus the square of its top-layer part, so each norm condition determines one top-layer part up to sign. By (L1), $y$ is a function of $(y_0,y_1)$.
The work lies in counting the fibres: their number is the count of Theorem~\ref{thm:A} divided by the size of a fibre (Theorem~\ref{thm:8e}(c)).

The split $V=V_+\oplus V_-$ comes from the substitution $y\mapsto y^{(u)}$ of Theorem~\ref{thm:B}. Once a fibre is fixed, the proof extends the top data $\F_3$-linearly from the fibre to all of $V$ (the \emph{formal top function} of
Section~\ref{sec:8e}). On the formal top function, $T$ acts by composition with the map $\xi\mapsto-\xi$ of the top layer, and at the points of the fibre it is the substitution itself, which preserves $y_0$ and replaces $y_1$ by its conjugate $\overline{y_1}=y_{1+n/2}$. The top-layer part of $y_0$, a plain sum over the top layer, is fixed by $T$, while that of $y_1$, which carries the factor $\xi^{-1}$, changes sign.
So the first vanishes on $V_-$, where $T=-1$, and the second on $V_+$, where $T=1$. Together the two parts determine the point of $V$: by (L1), which the formal top function also satisfies in Fourier form (Section~\ref{sec:8e}), they determine the whole top-layer part of $y$, and Fourier inversion turns this into the top data, which give the point. Hence the top-layer part of $y_0$ alone determines the $V_+$-component, and that of $y_1$ the $V_-$-component, which is the injectivity in Theorem~\ref{thm:B}. So the condition $\Nm(y_0)=-1$ determines the $V_+$-component of a point of the fibre up to sign, and $\Nm(y_1)=-1$ determines its $V_-$-component up to sign.

For $n=2^e$ with $e\ge5$ odd the two conditions are not independent: the points of a fibre form a conic
in $V$ (Theorem~\ref{thm:decoupling}(c)), not a product of a subset of $V_+$ and a subset of $V_-$, so the $V_+$- and $V_-$-components allowed by the two conditions need not combine to a point of the fibre. For other $n$, Theorem~\ref{thm:8e}(c) describes the points of a fibre block by block (Table~\ref{tab:blocks} lists the blocks for the five smallest $n\equiv8\pmod{24}$). For every $n\equiv8\pmod{24}$ and $\sigma=2$, Xia's system has a solution if and only if, in some fibre, a $V_+$-component allowed by $\Nm(y_0)=-1$ and a $V_-$-component allowed by $\Nm(y_1)=-1$ add up to a point of the fibre. This is the open question drawn in Figure~\ref{fig:beforeafter}.

Xia also derived systems in every characteristic $r\nmid pn$ \cite[Theorem~3.4]{Xia}. They have the same shape as \eqref{eq:xia12} because $2\in H$ \cite[Lemma~4.1]{Xia}. In these systems, (L1) becomes
$y_{s+\sigma_r}=y_s^r$, with a shift $\sigma_r$ in place of $\sigma$, and (L2), (L3) read $y_sy_{s+n/2}=n^3$ and
$\sum_ty_ty_{s+t}=n(1-p)$. Here Xia's shift $\sigma_r$ is defined by $\chi_r(r)=\varpi_r^{\sigma_r}$ for an $r$-adic multiplicative character $\chi_r$ of order $n$ on $\F_p$ (values in $\mathbb{C}_r$, as for $r=3$ in Section~\ref{sec:xia}) and a
primitive $n$-th root of unity $\varpi_r$. For $r=3$, with $\varpi_3$ chosen so that $\sigma_3\mid n$ (as in Section~\ref{sec:xia}), it is the $\sigma$ of $n$. The character $\chi_r^{n/2}$ is the quadratic character of $\F_p$, so $(-1)^{\sigma_r}=\chi_r(r)^{n/2}=(r/p)$. Since $4\mid n$, we have
$p\equiv1\pmod4$, and $r$ is odd as $r\nmid n$, so $(r/p)=(p/r)$ by quadratic reciprocity. Hence $\sigma_r$ satisfies the \emph{sign condition}
$(-1)^{\sigma_r}=(p/r)$, which is \cite[Lemma~3.5]{Xia} in our setting. This argument needs only that $p$ is prime, not that a counterexample exists. In the \emph{norm-free system in characteristic $r$}, (L2) is
again replaced by its sum, $R(n/2)=n^4$; (L4) is unchanged, and the unknowns lie in $\F_{r^{n/g}}$ with $g=\gcd(\sigma_r,n)$.

\begin{mainthm}\label{thm:C}
Let $8\mid n$ (here $3\mid n$ is allowed), let $2^a$ be the $2$-part of $n$, and let $r$ be a prime with $r\nmid pn$ and $r\not\equiv-1\pmod{2^a}$. Let $\sigma_r$ be any integer (Xia's shift is one choice),
and let $L_i$ be the common length of $O$ and $O^{-1}$ for the $i$-th pair $\{O,O^{-1}\}$ of orbits of
$\xi\mapsto\xi^r$ on the elements of $\mu_n$ (in an algebraic closure of $\F_r$) whose order is divisible by $2^a$. If
$(-1)^{\sigma_r}\ne(p/r)$, the norm-free system in characteristic $r$ (Section~\ref{sec:L9r}) has no solution; if
$(-1)^{\sigma_r}=(p/r)$, it has exactly $4\prod_{i}(r^{L_i}-1)$ solutions.
\end{mainthm}

Theorem~\ref{thm:C} is Theorem~\ref{thm:L9r}. Its proof follows that of Theorem~\ref{thm:A} with $3$ replaced by $r$; the new
point is where the sign condition enters. Here $S:=\hy(-1)$ satisfies $S^2=\kappa:=n^2p$, and at the first step down from the top
layer the Frobenius law picks up the factor $(-1)^{\sigma_r}S^{r-1}$, which is $(-1)^{\sigma_r}(p/r)$ by Euler's criterion
($S^{r-1}=\kappa^{(r-1)/2}$). Thus the descent (the construction from the top layer down) closes exactly when $(-1)^{\sigma_r}=(p/r)$; otherwise the forced values contradict
the reflection law. Xia's own shift $\sigma_r$ always satisfies the sign condition, so the case without solutions concerns only
other shifts. Hence, for $r\not\equiv-1\pmod{2^a}$, and for every $r$ when $n=2^a$, no argument that uses one of these systems
without its norm equation can exclude a counterexample (Corollary~\ref{cor:L9r}). What is new in Theorem~\ref{thm:C} is the exact count and
the sufficiency of the sign condition for the norm-free system, not the systems or the sign condition themselves.

The proofs use the discrete Fourier transform on $\mu_n$, finite group theory and linear algebra over finite fields.
Section~\ref{sec:xia} recalls Xia's system and puts it in Fourier form. Section~\ref{sec:pow2} treats $n=2^e$, and Sections~\ref{sec:normfree} and~\ref{sec:8e} prove Theorems~\ref{thm:A} and~\ref{thm:B}.
Section~\ref{sec:otherprimes} first treats $r=5$ for $n=2^e$, where one norm condition on $y_0$ remains
(Corollary~\ref{cor:r5norm}), and then proves Theorem~\ref{thm:C}. An expanded version of
this paper, with further results, is posted on Zenodo \cite{expanded}.

\section{Xia's system and its Fourier form}\label{sec:xia}
We recall Xia's theorem, reduce the system for $\sigma=2$ to the norm-free system and two norm conditions, and put the
equations in the Fourier form that the later sections use.

\subsection{Xia's theorem}
Let $n\ge2$ and $p:=n^2+n+1$. We write $H$ for the subgroup of order $n+1$ of $\F_p^{\times}$ when $p$ is prime.
\begin{theorem}[{Xia \cite[Theorem~1.3(b)]{Xia}}]\label{thm:xia}
If there exists a finite non-Desarguesian flag-transitive projective plane of order $n$, then $p=n^2+n+1$ is prime,
$n\equiv8\pmod{24}$, $n>8$, and there exist a positive even integer $\sigma$ dividing $n$ and $y_0,\dots,y_{n-1}\in\F_{3^{n/\sigma}}$
such that \eqref{eq:xia12} of the introduction holds.
\end{theorem}
The system \eqref{eq:xia12} is the system~(12) in \cite[Conjecture~5.2]{Xia}. In (L4) the factor $y_s+y_{s+n/2}$ multiplies the whole
alternating sum. The integer $\sigma$ comes from the proof of Theorem~1.3 in \cite{Xia}: if $\chi$ is a $3$-adic multiplicative character of
order $n$ on $\F_p$, then $\chi(3)=\varpi^{\sigma}$ for a primitive $n$-th root of unity $\varpi$ in $\mathbb{C}_3$ and a positive
divisor $\sigma$ of $n$. Here $\mathbb{C}_3$ is the completion of an algebraic closure of $\mathbb{Q}_3$. This $\sigma$ is determined by $n$ (see the proof of Lemma~\ref{lem:sigma2}), and we call it the \emph{$\sigma$ of $n$}. By Theorem~\ref{thm:xia} and its proof in \cite{Xia}, to exclude the planes of order $n$ it suffices to prove that \eqref{eq:xia12} has no
solution for this $n$ and the $\sigma$ of $n$.

\begin{lemma}\label{lem:sigma2}
Let $8\mid n$ and let $p=n^2+n+1$ be prime. Then $3$ is a fourth power modulo $p$ if and only if $3\mid n$. Consequently, if
$n\equiv8\pmod{24}$, then the $\sigma$ of $n$ satisfies $\sigma\equiv2\pmod4$, and $\sigma=2$ when $n$ is a power of $2$.
\end{lemma}

\begin{proof}
Since $8\mid n$, $p\equiv1\pmod8$, so $-1$ is a fourth power modulo $p$, and $3$ is a fourth power if and only if $-3$ is. Since
$4p=(2n+1)^2+3$, we have $-3\equiv(2n+1)^2\pmod p$; as $-1$ is a square (and $x^2=z^4$ means $x=\pm z^2$), $-3$ is a fourth power if and only if $2n+1$ is a square
modulo $p$. Here $p$ is a prime larger than $2n+1$, so $\gcd(2n+1,p)=1$, and $3\nmid2n+1$ (else $3\mid4p$, so $p=3$). Applying Jacobi
reciprocity twice ($p\equiv2n+1\equiv1\pmod4$) and using $\bigl(\frac{4}{2n+1}\bigr)=1$ and $4p\equiv3\pmod{2n+1}$, we get
\[
\Bigl(\frac{2n+1}{p}\Bigr)=\Bigl(\frac{p}{2n+1}\Bigr)=\Bigl(\frac{4p}{2n+1}\Bigr)=\Bigl(\frac{3}{2n+1}\Bigr)=\Bigl(\frac{2n+1}{3}\Bigr),
\]
which is $1$ if and only if $2n+1\equiv1\pmod3$, that is, $3\mid n$.

For the consequence, write $3=g^c$ for a generator $g$ of $\F_p^{\times}$. Since $\chi(g)$ is a primitive $n$-th root of unity,
$\chi(3)$ has order $n/\gcd(c,n)$. Xia takes $\varpi$ primitive and $\sigma\mid n$ with $\chi(3)=\varpi^{\sigma}$
\cite[proof of Theorem~1.3]{Xia}, so $\varpi^{\sigma}$ has order $n/\sigma$, and $\sigma=\gcd(c,n)$. As $H=\ker\chi$, $n/\sigma$ is also the order of $3$ in $\F_p^\times/H$. This does not depend on $g$: another generator is $g^u$ with $\gcd(u,p-1)=1$, and $3=(g^u)^{c'}$
gives $uc'\equiv c\pmod{p-1}$, so $\gcd(c',n)=\gcd(c,n)$ as $n\mid p-1$. Since $n\equiv8\pmod{24}$,
$n\equiv2\pmod3$, so $p\equiv4+2+1\equiv1\pmod3$; also $p\equiv1\pmod4$. Quadratic reciprocity then shows that $3$ is a square modulo
$p$, so $c$ is even. Since $3\nmid n$, by the first part $3$ is not a fourth power, so $c\equiv2\pmod4$. With $8\mid n$ this gives
$\sigma=2\gcd(c,n_{\mathrm{odd}})$, where $n_{\mathrm{odd}}$ is the odd part of $n$. Since $\gcd(c,n_{\mathrm{odd}})$ is odd,
$\sigma\equiv2\pmod4$, and $\sigma=2$ when $n$ is a power of $2$. (A power $n=2^e$ with $8\mid n$ and $p$ prime has $e$ odd: for $e$
even, $n\equiv1\pmod3$ and $3\mid p$. So it lies in the range $n\equiv8\pmod{24}$.)
\end{proof}

We call the residue class $n\equiv8\pmod{24}$ \emph{Xia's range}. If a non-Desarguesian flag-transitive plane of order $n=2^e$ exists, then $n$ is in Xia's range (Theorem~\ref{thm:xia}) and the $\sigma$ of $n$ is $2$ (Lemma~\ref{lem:sigma2}).
For $n_{\mathrm{odd}}>1$ the $\sigma$ of $n$ may exceed $2$. For $n=80$ it is $10$ by the proof of Lemma~\ref{lem:sigma2}, as $3^{1296}\equiv1\pmod{6481}$ makes $3$ a fifth power modulo $p$.
Proposition~\ref{prop:allsigma} counts the solutions of the norm-free system with shift $\sigma$ for every even divisor $\sigma$ of $n$. In the next subsection, apart from Definition~\ref{def:normfree}, $\sigma=2$ and $n$ is in Xia's range.
Then $m:=n/2\equiv4\pmod{12}$, so $m/2$ is even and $m\equiv1\pmod3$.

\subsection{The norm-free system and the two norm conditions}
With $\sigma=2$, (L1) ties every $y_t$ to $y_0$ or $y_1$, and (L2) reduces to two conditions. Put $F:=\F_{3^m}$, $\phi(x):=x^3$, $Q:=3^{m/2}$, $k_0:=\F_Q\subset F$, $\bar{x}:=\phi^{m/2}(x)=x^{Q}$ (the involution of $F$ over
$k_0$), and $\Nm:=\Nm_{F/k_0}$, so $\Nm(x)=x\bar x$. By (L1) with $\sigma=2$,
\[
y_{2k}=\phi^k(y_0),\qquad y_{2k+1}=\phi^k(y_1)\qquad(k\in\mathbb{Z}/m),
\]
and $y_{t+m}=\overline{y_t}$. Hence (L2) holds if and only if $\Nm(y_0)=\Nm(y_1)=-1$.

Let $R(s):=\sum_{t}y_t\,y_{t+s}$ for $s\in\mathbb{Z}/n$; then $R(-s)=R(s)$, so (L3) gives $R(s)=0$ for every $s\not\equiv m$, and
(L2) gives $R(m)=\sum_t(-1)=-n$, which is $1$ in $\F_3$ as $n\equiv2\pmod3$. Let
\[
S:=\sum_{t=0}^{n-1}(-1)^t y_t .
\]
\begin{definition}\label{def:normfree}
Let $\sigma$ be a divisor of $n$. The \emph{norm-free system with shift $\sigma$} is the system (L1), (L3), $R(m)=1$, (L4) for
$y\in\F_{3^{n/\sigma}}^{\,n}$. For $\sigma=2$ we call it the \emph{norm-free system}; then $y\in F^n$.
\end{definition}
Hence the solutions of \eqref{eq:xia12} with $\sigma=2$ are exactly the solutions of the norm-free system with $\Nm(y_0)=\Nm(y_1)=-1$.

\subsection{Fourier form}
In this subsection $n$ is any even integer with $3\nmid n$, $m=n/2$, $F=\F_{3^m}$, and the norm-free system is defined as in
Definition~\ref{def:normfree}. Let $\mu_n$ be the group of $n$-th roots of unity in an algebraic closure $\overline{\F}_3$ of $F$.
For $y\in F^n$ put
\[
\hy(\xi):=\sum_{t\in\mathbb{Z}/n}y_t\,\xi^t\qquad(\xi\in\mu_n),\qquad\text{so}\qquad y_t=n^{-1}\sum_{\xi\in\mu_n}\hy(\xi)\,\xi^{-t}.
\]
Then $S=\hy(-1)$.

\begin{proposition}\label{prop:fourier}
Let $n$ be even with $3\nmid n$. The map $y\mapsto\hy$ is a bijection from the solutions of the norm-free system onto the functions
$\hy\colon\mu_n\to\overline{\F}_3$ with
\begin{align*}
&\text{(F1)}\quad \hy(\xi^3)=\xi^6\,\hy(\xi)^3,\\
&\text{(F3)}\quad \hy(\xi)\,\hy(\xi^{-1})=\xi^m,\\
&\text{(F4)}\quad \hy(\xi)\,\hy(-\xi)=\hy(-1)\,\hy(\xi^2)
\end{align*}
for all $\xi\in\mu_n$ (the labels follow (L1), (L3), (L4); there is no (F2), as (L2) has been replaced by $R(m)=1$). Here (F1) is equivalent to (L1), (F3) to (L3) together with $R(m)=1$, and (F4) to (L4). Moreover,
$\hy$ has no zero on $\mu_n$, $\hy(\xi^{3^k})=\xi^{2k3^k}\hy(\xi)^{3^k}$ for every $k\ge0$, and $S^2=(-1)^m$; so $S^2=1$ when $m$
is even, in particular in Xia's range.
\end{proposition}

\begin{proof}
(F1). We have $\hy(\xi)^3=\sum_t y_t^3\xi^{3t}$. If (L1) holds, this is $\sum_t y_{t+2}\xi^{3t}=\xi^{-6}\hy(\xi^3)$. Conversely, if (F1) holds
on $\mu_n$, then cubing the inversion formula and using that $\xi\mapsto\xi^3$ permutes $\mu_n$ (and $n^{-1}\in\F_3$) gives $y_t^3=y_{t+2}$; then
$y_t^{3^m}=y_{t+n}=y_t$, so $y_t\in F$. Iterating (F1) gives $\hy(\xi^{3^k})=\xi^{c_k}\hy(\xi)^{3^k}$ with $c_0=0$ and
$c_{k+1}=6\cdot3^k+3c_k$, so $c_k=2k\,3^k$.

(F3). We have $\hy(\xi)\hy(\xi^{-1})=\sum_{s}R(s)\xi^s$. Write $[P]$ for $1$ if $P$ holds and $0$ otherwise; the condition $R(s)=[s=m]$ for all $s\in\mathbb{Z}/n$ is exactly (L3) together with $R(m)=1$.
By the inversion formula over $s$, this is equivalent to (F3) on all of $\mu_n$.

(F4). Let $c(w):=\sum_t(-1)^t y_t\,y_{w-t}$; then $\sum_w c(w)\xi^w=\hy(-\xi)\hy(\xi)$. For odd $w$ the substitution $t\mapsto w-t$
changes the sign of every term, so $c(w)=0$. (L4) says $c(2s)=S\,(y_s+y_{s+m})$ for $0\le s<m$; for $s\ge m$ both sides are
unchanged by $s\mapsto s-m$, as $2s\equiv2(s-m)\pmod n$. Since $\sum_{s\in\mathbb{Z}/m}(y_s+y_{s+m})\xi^{2s}=\sum_{s\in\mathbb{Z}/n}y_s\xi^{2s}
=\hy(\xi^2)$, (L4) is equivalent to (F4) on $\mu_n$, with $S=\hy(-1)$.

Finally, (F3) shows that $\hy$ has no zero, and (F3) at $\xi=-1$ gives $S^2=\hy(-1)^2=(-1)^m$.
\end{proof}

\begin{remark}\label{rem:gauss}
The identities (F1), (F3), (F4) have the shape of the Frobenius law, the reflection law and the Hasse--Davenport product law for
Gauss sums (for the last two see \cite[Lemma~2.1]{Xia}). This is expected: in Xia's proof the $y_s$ are reductions of the sums $g_s$ of \cite[(1)]{Xia}, which are $n$ times Gauss
periods \cite[\S2.3 and proof of Theorem~3.4]{Xia}.
\end{remark}

\begin{remark}[the two halves]\label{rem:decouple}
Let $m$ be even. By (L1), $y_{t+m}=\overline{y_t}$. Write $y=y^++y^-$ with $y^+:=(y+\bar y)/2\in k_0^{\,n}$ (of period $m$) and
$y^-:=(y-\bar y)/2$, so $\overline{y^-_t}=-y^-_t$ and $y^-_{t+m}=-y^-_t$. In (L3) and (L4) the cross terms
$\sum_t y^+_t y^-_{t+s}$ and $\sum_t(-1)^t y^+_t y^-_{2s-t}$ change sign under $t\mapsto t+m$, so they vanish. Hence (L3) splits:
$y^+$ has perfect periodic and $y^-$ perfect negaperiodic autocorrelation. (L4) does not split: its right side is
$S(y_s+y_{s+m})=2Sy^+_s$. As $y^+$ has period $m$ and $y^-_{t+m}=-y^-_t$, $\hy^{+}$ vanishes where $\xi^m=-1$ and $\hy^{-}$
where $\xi^m=1$. Thus $\hy=\hy^{+}$ on $\mu_m$ and $\hy=\hy^{-}$ on $\mu_n\setminus\mu_m$, and in the Fourier domain (L4) reads
\[
\hy^{+}(\xi)\,\hy^{+}(-\xi)=S\,\hy^{+}(\xi^2)\quad(\xi\in\mu_m),\qquad \hy^{-}(\xi)\,\hy^{-}(-\xi)=S\,\hy^{+}(\xi^2)\quad(\xi\in\mu_n\setminus\mu_m).
\]
So (L4) couples the halves, and the norm equation, $(y^+_t)^2-(y^-_t)^2=-1$ for every $t$, couples them index by index.
Since $\mu_m$ is the union of the lower layers and $\mu_n\setminus\mu_m$ is the top layer, $y^+$ is the lower-layer part of $y$ and
$y^-$ its top-layer part. Theorem~\ref{thm:B} fixes the first and studies the second.
\end{remark}

\section{The case \texorpdfstring{$n=2^e$}{n=2\textasciicircum e}}\label{sec:pow2}

We treat $n=2^e$ first because every map is explicit here, and because for a possible counterexample of such an order the $\sigma$ of $n$ is $2$ (Lemma~\ref{lem:sigma2}), so that Theorem~\ref{thm:B} bears on it. In this section $n=2^e$ with $e\ge3$, $m=n/2$, $Q=3^{m/2}$, $F=\F_{3^m}$ and $k_0=\F_Q$, as in Section~\ref{sec:xia}. Such an $n$ is
in Xia's range ($n\equiv8\pmod{24}$) exactly when $e$ is odd. We solve the norm-free system completely: its solutions are given by one parameter $\theta$ and
two signs.

\subsection{One parameter and two signs}\label{sec:lemma8}
\begin{theorem}\label{thm:lemma8}
Let $n=2^e$ with $e\ge3$, and fix $\xi_0\in F$ of order $n$. The norm-free system has exactly $4(Q-1)$ solutions $y\in F^n$. The map
$y\mapsto(\hy(\xi_0),S,\hy(1))$ is a bijection onto
\[
\{\theta\in F:\ \theta^{Q-1}=-1\}\times\{1,-1\}\times\{1,-1\}.
\]
\end{theorem}
The first set has $Q-1$ elements: $2(Q-1)$ divides $3^m-1=(Q-1)(Q+1)$, and the set is $\mu_{2(Q-1)}\setminus\mu_{Q-1}$.

\begin{proof}[Proof of Theorem~\ref{thm:lemma8}]
\emph{Step 1 (the group $\mu_n$).} By the lifting-the-exponent lemma ($v_2$ is the $2$-adic valuation), $v_2(3^m-1)=v_2(m)+2=e+1$ and $v_2(Q-1)=v_2(m/2)+2=e$ (as $m/2=2^{e-2}$ is
even), so $\mu_n\subset k_0\subset F$. Further $(\mathbb{Z}/2^e)^{\times}=\{\pm1\}\times\langle3\rangle$ with $\ord(3)=2^{e-2}=m/2$. Hence the
elements of order $n$ form two Frobenius orbits $O=\{\xi_0^{3^k}\}$ and $O^{-1}=\{\xi_0^{-3^k}\}$ ($k\bmod m/2$), exchanged by
$\xi\mapsto\xi^{-1}$. Every element of order $2^j$, $1\le j\le e-1$, has exactly two square roots $\pm\xi$ in $\mu_n$, both of
order $2^{j+1}$.

\emph{Step 2 (top layer).} Given a solution, put $\theta:=\hy(\xi_0)$; it is non-zero by Proposition~\ref{prop:fourier}. The iterate of
(F1) with $k=m/2$ (so $3^k=Q\equiv1\pmod n$) gives
\[
\theta=\xi_0^{2kQ}\theta^Q=\xi_0^{mQ}\theta^Q=-\theta^Q,
\]
as $\xi_0^m=-1$ and $Q$ is odd; that is, $\theta^{Q-1}=-1$. Conversely, for such $\theta$ define $\hy(\xi_0^{3^k}):=\xi_0^{2k3^k}\theta^{3^k}$ for
$k=0,\dots,m/2-1$. Then (F1) holds along $O$; at the wrap $k=m/2-1\to0$ (where (F1) closes up after going once around the orbit) it is the identity $\theta=-\theta^Q$. Define $\hy$ on $O^{-1}$ by
(F3): $\hy(\xi^{-1}):=\xi^m/\hy(\xi)=-1/\hy(\xi)$. The orbits $O$ and $O^{-1}$ are disjoint, as $-1\notin\langle3\rangle$ modulo $2^e$
($\langle3\rangle=\{1,3\}$ modulo $8$), so this does not clash with the definition on $O$. (F1) on $O^{-1}$:
$\hy(\xi^{-3})=-1/\hy(\xi^3)=-1/(\xi^6\hy(\xi)^3)=(\xi^{-1})^6\bigl(-1/\hy(\xi)\bigr)^3=(\xi^{-1})^6\hy(\xi^{-1})^3$.

\emph{Step 3 (descent, $j=e-1,\dots,1$).} Fix a sign $S\in\{1,-1\}$ (for a given solution, $S=\hy(-1)$; see Step~4).
For $\eta$ of order $2^j$ write $\eta=\xi^2$ with $\xi$ of order $2^{j+1}$ and define
\[
\hy(\eta):=S\,\hy(\xi)\,\hy(-\xi)
\]
(by (F4); the two roots $\pm\xi$ give the same product). If (F1) and (F3) hold on the layer of order $2^{j+1}$, they hold at $\eta$:
since $\eta^3=(\xi^3)^2$ and $-(\xi^3)=(-\xi)^3$,
\[
\hy(\eta^3)=S\,\hy(\xi^3)\hy(-\xi^3)=S\,\xi^{12}\bigl(\hy(\xi)\hy(-\xi)\bigr)^3=S\,\xi^{12}\bigl(S\hy(\eta)\bigr)^3=\eta^6\,\hy(\eta)^3
\]
(using $S^4=1$), and
\[
\hy(\eta)\hy(\eta^{-1})=S^2\bigl[\hy(\xi)\hy(\xi^{-1})\bigr]\bigl[\hy(-\xi)\hy(-\xi^{-1})\bigr]=\xi^m(-\xi)^m=\xi^{2m}=\eta^m
\]
($m$ even). (F4) holds at every $\xi$ of order at least $4$: it is the definition of $\hy(\xi^2)$. This descent is the
classical Hasse--Davenport computation for Gauss sums of $2$-power order (compare \cite[Lemma~2.1(b)]{Xia}).

\emph{Step 4 (bottom).} The elements of order $4$ of $\mu_n$ are $\pm\iota$, where $\iota:=\xi_0^{n/4}$. The step $j=1$ gives
$\hy(-1)=S\,\hy(\iota)\hy(-\iota)=S\,\iota^m=S$ by (F3) at $\iota$, as $4\mid m$. So (F4) at $\xi=\pm1$, which reads $\hy(-1)\hy(1)=S\,\hy(1)$, holds for every value of $\hy(1)$; (F3) at $1$ forces
$\hy(1)^2=1$, and then (F1) at $1$ holds. (F3) at $-1$ gives $S^2=1$. Finally $S=\hy(-1)=\sum_t(-1)^ty_t$, so the $S$ used in (F4) is
the $S$ of $y$, as (L4) requires.

\emph{Step 5 (count).} By Proposition~\ref{prop:fourier}, the $y$ built from $(\theta,S,\hy(1))$ solves the norm-free system. Conversely,
every value of $\hy$ of a solution is forced by $(\theta,S,\hy(1))$ through Steps~2--4, and $y\leftrightarrow\hy$ is a bijection
($n$ is invertible modulo $3$). Hence the map of the theorem is a bijection, and the count is $(Q-1)\cdot2\cdot2$.
\end{proof}

\begin{corollary}\label{cor:lemma8}
Let $n=2^e$ with $e\ge3$ odd. Then \eqref{eq:xia12} with $\sigma=2$ has a solution if and only if some $\theta$ with $\theta^{Q-1}=-1$,
together with some signs $S$ and $\hy(1)$, gives $\Nm(y_0)=\Nm(y_1)=-1$, where $y_0$ and $y_1$ are computed from
$(\theta,S,\hy(1))$ by the construction in the proof of Theorem~\ref{thm:lemma8}.
\end{corollary}

\begin{proof}
For $e$ odd, $n\equiv8\pmod{24}$, and by Section~\ref{sec:xia} the solutions of \eqref{eq:xia12} with $\sigma=2$ are the solutions of
the norm-free system with $\Nm(y_0)=\Nm(y_1)=-1$. Apply Theorem~\ref{thm:lemma8}.
\end{proof}

\begin{remark}[translation]\label{rem:shift}
The translation $y_t\mapsto y_{t+1}$ maps the solution set of the norm-free system to itself: (L1), (L3) and $R(m)$ are translation invariant, and in (L4)
$\sum_t(-1)^ty_{t+1}y_{2s+1-t}=-c(2s+2)=-S\,(y_{s+1}+y_{s+1+m})$, while $S$ becomes $-S$. In the parameters of
Theorem~\ref{thm:lemma8} it acts by $(\theta,S,\hy(1))\mapsto(\xi_0^{-1}\theta,-S,\hy(1))$, and it maps $y_0$ to $y_1$. So the two norm
conditions of Corollary~\ref{cor:lemma8} are exchanged by a symmetry of the system.
\end{remark}

\subsection{The two norm conditions on the eigenspaces of \texorpdfstring{$T$}{T}}\label{sec:lemma8c}
In this subsection $n=2^e$ with $e\ge4$. This is the one-block case of Section~\ref{sec:8e}. In this case the two components $\theta_+,\theta_-$ of the parameter (Theorem~\ref{thm:decoupling}(c)) are tied to each other by a conic. Put
\[
q:=3^{m/4}=3^{n/8},\qquad \iota:=\xi_0^{\,n/4},\qquad V:=\{x\in F:\ x^Q=-x\},
\]
so $Q=q^2$, $\iota$ has order $4$ and lies in $\F_9\subset k_0$, and $V$ is an $\F_3$-subspace of $F$ of dimension $m/2$ whose non-zero
elements are exactly the parameters $\theta$ of Theorem~\ref{thm:lemma8}. Since $m/4=2^{e-3}$ is even, $q\equiv1\pmod4$, so $\iota^q=\iota$;
and by the lifting-the-exponent lemma, $v_2(q-1)=e-1$, that is,
\begin{equation}\label{eq:qmodn}
q\equiv1+n/2\pmod n .
\end{equation}
For a parameter $\theta$ put $\nu:=\theta^{1+q}$. Then $\nu^{q-1}=\theta^{Q-1}=-1$, so $\nu^q=-\nu$ and $\nu\in k_0$. For a solution we write
$y_j=y_j^++y_j^-$ ($j=0,1$) with $y_j^{\pm}=(y_j\pm\overline{y_j})/2$, as in Remark~\ref{rem:decouple}; then
$\Nm(y_j)=(y_j^+)^2-(y_j^-)^2$. The signs in $y_j^{\pm}$ refer to the conjugation $x\mapsto\overline{x}$, not to the eigenspaces $V_\pm$ of Theorem~\ref{thm:decoupling}.
For $\nu\in k_0$ with $\nu^{q-1}=-1$ define the $\F_3$-linear maps $F\to F$ below; by Theorem~\ref{thm:decoupling}(b) they give
the top-layer parts $y_0^-$, $y_1^-$ of $y_0$, $y_1$ in terms of the parameter $\theta$:
\begin{align*}
\Lambda_\nu(x)&:=\sum_{k=0}^{m/4-1}\Bigl(\xi_0^{\,2k3^k}-\xi_0^{-2k3^k}(\iota\nu)^{-3^k}\Bigr)x^{3^k},\\
\Lambda'_\nu(x)&:=\sum_{k=0}^{m/4-1}\Bigl(\xi_0^{\,(2k-1)3^k}+\xi_0^{-(2k-1)3^k}(\iota\nu)^{-3^k}\Bigr)x^{3^k}.
\end{align*}

\begin{theorem}\label{thm:decoupling}
Let $n=2^e$ with $e\ge4$.
\begin{enumerate}
\item[(a)] $T(x):=\iota x^q$ is an $\F_3$-linear involution of $V$. Hence $V=V_+\oplus V_-$ with $V_\pm:=\{x\in V:\ T x=\pm x\}$, and
each of $V_+$, $V_-$ is a line over $\F_q$.
\item[(b)] For every solution $(\theta,S,\hy(1))$ of the norm-free system, with $\nu=\theta^{1+q}$,
\[
y_0^-=n^{-1}\Lambda_\nu(\theta+T\theta),\qquad y_1^-=n^{-1}\Lambda'_\nu(\theta-T\theta).
\]
\item[(c)] $\nu=-\iota\,\theta\,T(\theta)$. With $\theta=\theta_++\theta_-$, where $\theta_\pm\in V_\pm$, this reads $\theta_+^2-\theta_-^2=\iota\nu$. The values
$y_0^+$ and $y_1^+$ depend only on $(\nu,S,\hy(1))$; hence $y_0$ depends only on $(\nu,S,\hy(1),\theta_+)$ and $y_1$ only on
$(\nu,S,\hy(1),\theta_-)$. The map $T$ sends parameters to parameters, preserves $\nu$, and satisfies $y_0(T\theta)=y_0(\theta)$ and
$y_1(T\theta)=\overline{y_1(\theta)}$ (with the same $S$ and $\hy(1)$).
\item[(d)] For every $\nu\in k_0$ with $\nu^{q-1}=-1$, $\Lambda_\nu$ is injective on $V_+$ and $\Lambda'_\nu$ is injective on $V_-$.
Hence the $\F_3$-linear map $x\mapsto n^{-1}\Lambda_\nu(x+Tx)$ on $V$ has kernel exactly $V_-$.
\end{enumerate}
\end{theorem}

By (a), $\theta+T\theta=2\theta_+=-\theta_+$ and $\theta-T\theta=-\theta_-$. So, with Corollary~\ref{cor:lemma8}, each of the two norm conditions involves only one of the two
components $\theta_+$, $\theta_-$ of the parameter:

\begin{corollary}\label{cor:decoupling}
Let $n=2^e$ with $e\ge5$ odd, so that $q=3^{n/8}$.
\begin{enumerate}
\item[(i)] System~\eqref{eq:xia12} with $\sigma=2$ has a solution if and only if there exist $\nu$ with $\nu^{q-1}=-1$, signs $S$, $\hy(1)$, and
$(\theta_+,\theta_-)\in V_+\times V_-$ on the conic $\theta_+^2-\theta_-^2=\iota\nu$ with
\[
\Nm\bigl(y_0^+ + n^{-1}\Lambda_\nu(-\theta_+)\bigr)=-1\quad\text{and}\quad\Nm\bigl(y_1^+ + n^{-1}\Lambda'_\nu(-\theta_-)\bigr)=-1,
\]
where $y_0^+$, $y_1^+$ are the values determined by $(\nu,S,\hy(1))$. The first condition involves only $\theta_+$, the second only $\theta_-$.
\item[(ii)] Above each triple $(\nu,S,\hy(1))$, that is, in each fibre of Theorem~\ref{thm:B}, system~\eqref{eq:xia12} with $\sigma=2$ has at most $4$ solutions; if there are any, they
form the orbit $\{\pm\theta_+\pm\theta_-\}$ of the group generated by $T$ and $\theta\mapsto-\theta$, so there are $0$, $2$ or $4$ of them.
Hence \eqref{eq:xia12} with $\sigma=2$ has at most $16(q-1)=16(3^{n/8}-1)$ solutions.
\end{enumerate}
\end{corollary}
For comparison, the norm-free system has $4(Q-1)=4(q^2-1)$ solutions (Theorem~\ref{thm:lemma8}); for $n=32$ the bound is $1\,280$, compared with
$26\,240$, and for $n=128$ the two numbers are $688\,747\,520$ and $7\,412\,080\,755\,407\,360$.

\begin{proof}[Proof of Theorem~\ref{thm:decoupling}]
(a) For $x\in V$, $(\iota x^q)^Q=\iota(x^Q)^q=-\iota x^q$, as $\iota\in k_0$; so $T(V)\subseteq V$. Further
$T^2x=\iota^{1+q}x^{q^2}=\iota^2x^Q=-\iota^2x=x$. As $2$ is invertible modulo $3$, $V=V_+\oplus V_-$. For every constant $c$ the map $x\mapsto x^q-cx$ is
$\F_q$-linear, so $V_\pm=\{x\in V:\ x^q=\pm\iota^{-1}x\}$ are $\F_q$-subspaces; each has at most $q$ elements (roots of $x^q=\pm\iota^{-1}x$),
and $|V|=q^2$, so each is a line.

(b) By Step~2 of the proof of Theorem~\ref{thm:lemma8} and (F3),
\[
\hy(\xi_0^{3^k})=\xi_0^{2k3^k}\theta^{3^k},\qquad \hy(\xi_0^{-3^k})=-\xi_0^{-2k3^k}\theta^{-3^k}\qquad(k\ge0),
\]
where for $k\ge m/2$ the formulas follow from (F1), the step from $k$ to $k+m/2$ being the wrap $\theta^Q=-\theta$ (as $\xi_0^{mQ}=-1$). By
Remark~\ref{rem:decouple}, $\hy=\hy^-$ on $O\cup O^{-1}=\mu_n\setminus\mu_m$, so $y_0^-=n^{-1}\sum_{\xi\in O\cup O^{-1}}\hy(\xi)$ and
$y_1^-=n^{-1}\sum_{\xi\in O\cup O^{-1}}\hy(\xi)\xi^{-1}$. Pair the index $k$ with $k+m/4$ for $0\le k<m/4$. By \eqref{eq:qmodn},
$2(k+m/4)3^{k+m/4}\equiv2k3^k+(n/4)3^k\pmod n$, so
\[
\xi_0^{2(k+m/4)3^{k+m/4}}=\xi_0^{2k3^k}\iota^{3^k}.
\]
On $O$, since $3^{k+m/4}=q3^k$, the pair contributes $\xi_0^{2k3^k}\bigl(\theta^{3^k}+\iota^{3^k}\theta^{q3^k}\bigr)=\xi_0^{2k3^k}(\theta+\iota\theta^q)^{3^k}$.
On $O^{-1}$ use $\theta^{-1}=\theta^q/\nu$: then $\theta^{-3^k}=\nu^{-3^k}\theta^{q3^k}$, and $\theta^{-q3^k}=(\theta^{q^2}\nu^{-q})^{3^k}=\bigl((-\theta)(-\nu^{-1})\bigr)^{3^k}
=\nu^{-3^k}\theta^{3^k}$, so the pair contributes
\[
-\xi_0^{-2k3^k}\nu^{-3^k}\bigl(\theta^{q3^k}+\iota^{-3^k}\theta^{3^k}\bigr)=-\xi_0^{-2k3^k}(\iota\nu)^{-3^k}(\theta+\iota\theta^q)^{3^k}.
\]
Summing over $k<m/4$ gives $y_0^-=n^{-1}\Lambda_\nu(\theta+T\theta)$. For $y_1^-$ the extra factor $\xi^{-1}$ is $\xi_0^{-3^k}$ on $O$ and
$\xi_0^{3^k}$ on $O^{-1}$, and at the paired index the extra factor is multiplied by $\xi_0^{-(n/2)3^k}=-1$; the same steps give
$y_1^-=n^{-1}\Lambda'_\nu(\theta-T\theta)$.

These computations use only $\theta^Q=-\theta$ and $\nu^q=-\nu$. Fix $\nu$ with $\nu^{q-1}=-1$, and for $x\in V$ define
the function $h_x$ on $O\cup O^{-1}$ by $h_x(\xi_0^{3^k}):=\xi_0^{2k3^k}x^{3^k}$ and $h_x(\xi_0^{-3^k}):=-\xi_0^{-2k3^k}\nu^{-3^k}x^{q3^k}$. Then
\begin{equation}\label{eq:top-all-V}
n^{-1}\sum_{\xi\in O\cup O^{-1}}h_x(\xi)=n^{-1}\Lambda_\nu(x+Tx),\qquad n^{-1}\sum_{\xi\in O\cup O^{-1}}h_x(\xi)\xi^{-1}=n^{-1}\Lambda'_\nu(x-Tx)
\end{equation}
for every $x\in V$; for a parameter $x=\theta$ with $\theta^{1+q}=\nu$, $h_\theta=\hy$ on $O\cup O^{-1}$.

(c) $\theta^q=\iota^{-1}T\theta=-\iota\,T\theta$, so $\nu=\theta\theta^q=-\iota\,\theta\,T(\theta)=-\iota(\theta_++\theta_-)(\theta_+-\theta_-)$, and
$\theta_+^2-\theta_-^2=-\iota^{-1}\nu=\iota\nu$. Moreover, $T\theta$ is a non-zero element of $V$, hence a parameter, and
$(T\theta)^{1+q}=\iota^{1+q}\theta^q\theta^{q^2}=-\theta^q(-\theta)=\nu$.

The values $y_0^+$, $y_1^+$ are determined by $\hy$ on $\mu_m$ (Remark~\ref{rem:decouple}). Every element $\eta$ of order $m$ is $\rho^2$
with $\rho=\xi_0^{\pm3^k}$, and by \eqref{eq:qmodn} $-\rho=\rho^{1+n/2}=\rho^q$ lies in the same orbit as $\rho$. So Step~3 of the proof of
Theorem~\ref{thm:lemma8} gives $\hy(\eta)=S\,\hy(\rho)\hy(\rho^q)=S\,\xi_0^{2k3^k}\xi_0^{2(k+m/4)3^{k+m/4}}\,\nu^{3^k}$ for $\rho\in O$, and
$S\,\xi_0^{-2k3^k}\xi_0^{-2(k+m/4)3^{k+m/4}}\,\nu^{-3^k}$ for $\rho\in O^{-1}$. The values at the elements of order $2^{e-2},\dots,2$ are products of these values and $S$, and
$\hy(1)$ is the remaining value (Steps~3--4). Thus $\hy$ on $\mu_m$, and with it $y_0^+$ and $y_1^+$, depends only on $(\nu,S,\hy(1))$.
Finally $T\theta+T(T\theta)=\theta+T\theta$ and $T\theta-T(T\theta)=-(\theta-T\theta)$, so by (b) $y_0(T\theta)=y_0(\theta)$ and $y_1(T\theta)=y_1^+-y_1^-=\overline{y_1(\theta)}$.

(d) Fix $\nu$. For $x\in V$ let $h_x$ be as in (b), and put $y^-_t(x):=n^{-1}\sum_{\xi\in O\cup O^{-1}}h_x(\xi)\xi^{-t}$ for $t\in\mathbb{Z}/n$.
(i) $x\mapsto h_x$ is injective, as $h_x(\xi_0)=x$. (ii) $h_x\mapsto(y^-_t(x))_t$ is injective: it is the inverse Fourier transform of a
function supported on $O\cup O^{-1}$. (iii) $h_x$ satisfies (F1) on $O\cup O^{-1}$ for every $x\in V$: along $O$,
$\xi_0^{6\cdot3^k}\bigl(\xi_0^{2k3^k}x^{3^k}\bigr)^3=\xi_0^{2(k+1)3^{k+1}}x^{3^{k+1}}$, along $O^{-1}$ likewise, and the two wraps at $k=m/2$
use only $x^Q=-x$ and $\nu^Q=\nu$. As $n^{-1}\in\F_3$ and $\xi\mapsto\xi^3$ permutes $O\cup O^{-1}$,
\[
\phi\bigl(y^-_t(x)\bigr)=n^{-1}\sum_\xi h_x(\xi)^3\xi^{-3t}=n^{-1}\sum_\xi\xi^{-6}h_x(\xi^3)\xi^{-3t}=y^-_{t+2}(x),
\]
so $(y^-_0(x),y^-_1(x))$ determines every $y^-_t(x)$. (iv) By \eqref{eq:top-all-V}, $y^-_0(x)=n^{-1}\Lambda_\nu(x+Tx)$ and
$y^-_1(x)=n^{-1}\Lambda'_\nu(x-Tx)$. By (i)--(iv), $x\mapsto\bigl(\Lambda_\nu(x+Tx),\Lambda'_\nu(x-Tx)\bigr)$ is injective on $V$. For
$x\in V_+$ this is $(\Lambda_\nu(-x),0)$, so $\Lambda_\nu$ is injective on $V_+$; for $x\in V_-$ it is $(0,\Lambda'_\nu(-x))$, so $\Lambda'_\nu$
is injective on $V_-$. Since $x+Tx=-x_+$ for the $V_+$-component $x_+$ of $x$, the map $x\mapsto n^{-1}\Lambda_\nu(x+Tx)$ vanishes exactly when $x_+=0$, that is, on $V_-$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:decoupling}]
(i) For $e$ odd the solutions of \eqref{eq:xia12} with $\sigma=2$ are the solutions of the norm-free system with $\Nm(y_0)=\Nm(y_1)=-1$
(Corollary~\ref{cor:lemma8}). By Theorem~\ref{thm:lemma8} and Theorem~\ref{thm:decoupling}(b), (c), these are the parameters
$\theta=\theta_++\theta_-$ on the conic of (c) that, together with signs $S$ and $\hy(1)$, satisfy the two displayed conditions; conversely, since
$\theta^{1+q}=-\iota\,\theta\,T(\theta)$ for every $\theta\in V$, every $\theta=\theta_++\theta_-$ on the conic is non-zero and has $\theta^{1+q}=\nu$.

(ii) Let $(\theta,S,\hy(1))$ be a solution and $\nu=\theta^{1+q}$. From $\Nm(y_0)=(y_0^+)^2-(y_0^-)^2=-1$ and Theorem~\ref{thm:decoupling}(c),
$y_0^-$ is one of the two square roots of $(y_0^+)^2+1$, where $y_0^+$ is fixed by $(\nu,S,\hy(1))$. As $y_0^-=n^{-1}\Lambda_\nu(-\theta_+)$
and $\Lambda_\nu$ is injective and $\F_3$-linear on $V_+$ (Theorem~\ref{thm:decoupling}(d)), $\theta_+$ is one of two values $\pm x_0$.
Likewise $\Nm(y_1)=-1$ fixes $\theta_-$ up to sign. Hence at most $4$ solutions lie above $(\nu,S,\hy(1))$. The two norm conditions and the conic
are invariant under $T$ ($\theta_++\theta_-\mapsto\theta_+-\theta_-$) and under $\theta\mapsto-\theta$ (which preserves $\nu$, as $1+q$ is even), so the solutions
above $(\nu,S,\hy(1))$, if there are any, form one orbit of the group of order $4$ generated by these two maps, of size $2$ (when $\theta_+=0$ or $\theta_-=0$) or $4$. There are $q-1$
values of $\nu$ (the set $\mu_{2(q-1)}\setminus\mu_{q-1}$, as after Theorem~\ref{thm:lemma8} with $q$ for $Q$) and $4$ choices of the signs, so there are at most $16(q-1)$ solutions.
\end{proof}

\begin{remark}\label{rem:decoupling-shift}
(a) The translation of Remark~\ref{rem:shift}, $(\theta,S,\hy(1))\mapsto(\xi_0^{-1}\theta,-S,\hy(1))$, exchanges the two components: by \eqref{eq:qmodn},
$T(\xi_0^{-1}\theta)=\xi_0^{-q}T\theta=-\xi_0^{-1}T\theta$, so $\theta\mapsto\xi_0^{-1}\theta$ maps $V_-$ onto $V_+$. This matches the fact that the translation maps
$y_0$ to $y_1$.
(b) The hypothesis $e\ge4$, that is, $m/4$ even, is used for $\iota^q=\iota$ and for \eqref{eq:qmodn}, which fails at $e=3$ since $q=3\not\equiv5\pmod 8$. For $n=8$ (the order of $\mathrm{PG}(2,8)$), $m/4=1$ is odd and $T^2=-1$, so the theorem does not apply there.
(c) In Theorem~\ref{thm:decoupling} the two components remain coupled through
$\nu$, which enters $y_0^+$, $y_1^+$, $\Lambda_\nu$, $\Lambda'_\nu$ and the conic.
\end{remark}

\section{The norm-free system for general \texorpdfstring{$n$}{n}}\label{sec:normfree}

This section proves Theorem~\ref{thm:A} (Theorem~\ref{thm:normfree} and Proposition~\ref{prop:allsigma}). Here
$n=2^a n_{\mathrm{odd}}$ with $a\ge3$, $n_{\mathrm{odd}}$ odd and $3\nmid n$, and $m=n/2$; we use Proposition~\ref{prop:fourier},
which holds for every even $n$ with $3\nmid n$. With $F=\F_{3^m}$, we write $\mathrm{NF}(n)\subset F^n$ for the set of solutions of
the norm-free system (Definition~\ref{def:normfree}); as in Section~\ref{sec:xia}, $\mu_n$ lies in an algebraic closure
$\overline{\F}_3$ of $F$. Every $\xi\in\mu_n$ can be written
uniquely as $\xi=\zeta\alpha$ with $\zeta\in\mu_{2^a}$ and $\alpha\in\mu_{n_{\mathrm{odd}}}$; $\xi$ lies in layer $j(\xi):=\log_2\ord(\zeta)$.
As in the introduction, the top layer is $\mathcal L_a:=\{\xi:j(\xi)=a\}$, of size $m$, and layer $0$ (the bottom layer) is $\mu_{n_{\mathrm{odd}}}$. Let $\Xi_a$ be the set of the
$2^{a-1}$ elements of order $2^a$ of $\mu_{2^a}$.

\begin{theorem}\label{thm:normfree}
Let $n=2^a n_{\mathrm{odd}}$ as above. The orbits of $\xi\mapsto\xi^3$ on $\mathcal L_a$ come in pairs $\{O,O^{-1}\}$ with $O\ne O^{-1}$; for each pair
$i\in I$ ($I$ indexes the pairs) let $L_i$ be the common length of $O$ and $O^{-1}$, so that $\sum_{i\in I}L_i=n/4$. Then the number of
solutions $y\in F^n$ of the norm-free system is
\[
|\mathrm{NF}(n)|=4\prod_{i\in I}\bigl(3^{L_i}-1\bigr).
\]
In particular $\mathrm{NF}(n)$ is not empty, and $|\mathrm{NF}(n)|=4\,Q\prod_{i\in I}(1-3^{-L_i})$ with $Q=3^{n/4}$.
\end{theorem}

For $n=2^e$ there is one pair, of length $n/4$, and the count is the $4(Q-1)$ of Theorem~\ref{thm:lemma8}.

\begin{corollary}\label{cor:normfree}
Let $n\equiv8\pmod{24}$. Then \eqref{eq:xia12} with $\sigma=2$ has a solution if and only if some point of $\mathrm{NF}(n)$ has
$\Nm(y_0)=\Nm(y_1)=-1$. In particular, any proof that \eqref{eq:xia12} with $\sigma=2$ has no solution must use the norm equation (L2)
beyond its consequence $R(m)=1$.
\end{corollary}

\begin{proof}
By Section~\ref{sec:xia}, the solutions of \eqref{eq:xia12} with $\sigma=2$ are the points of $\mathrm{NF}(n)$ with
$\Nm(y_0)=\Nm(y_1)=-1$, and by Theorem~\ref{thm:normfree} $\mathrm{NF}(n)$ is not empty.
\end{proof}

Xia's heuristic \cite[Section~5]{Xia}, which compares the number of equations with the number of unknowns, cannot tell \eqref{eq:xia12} from the norm-free system: both have more equations than their $n$ unknowns ($5n/2$ and $2n+1$, respectively), yet by Theorem~\ref{thm:normfree} the norm-free system has solutions.

\subsection{Homogeneous laws}
If $\hy,\hy'$ satisfy (F1), (F3), (F4), then $\lambda:=\hy'/\hy$ satisfies the homogeneous laws
\[
\text{(h1)}\ \lambda(\xi^3)=\lambda(\xi)^3,\qquad \text{(h3)}\ \lambda(\xi)\,\lambda(\xi^{-1})=1,\qquad
\text{(h4)}\ \lambda(\xi)\,\lambda(-\xi)=\lambda(-1)\,\lambda(\xi^2),
\]
and conversely, if $\hy$ satisfies (F1), (F3), (F4) and $\lambda$ satisfies (h1), (h3), (h4), then $\lambda\hy$ satisfies (F1),
(F3), (F4). Hence $\mathrm{NF}(n)$, identified with the set of the $\hy$, is empty or a torsor under the group $K_n$ of solutions of
(h1), (h3), (h4): $K_n$ acts on it by multiplication, freely and transitively. The group $K_n$ is finite, since (h1) iterated $\ord_n(3)$
times gives $\lambda(\xi)^{3^{\ord_n(3)}-1}=1$.

\subsection{Proof of Theorem~\ref{thm:normfree}}
The proof fixes $\hy$ layer by layer, from the top layer down to layer~$0$. Table~\ref{tab:layers} lists the steps and the
choices at each layer. For $n=80$, Figure~\ref{fig:layers} draws the layers and Remark~\ref{rem:n80} follows the proof.

\begin{table}[ht]
\caption{The layers of $\mu_n$ in the proof of Theorem~\ref{thm:normfree}. The choices multiply to
$|\mathrm{NF}(n)|=4\prod_{i\in I}(3^{L_i}-1)$. Layer~$0$ uses $f$ and $P$ of Step~4 and $G$, $G^\tau$, $G''_0$ of Step~5.}\label{tab:layers}
\small
\begin{tabular}{>{\raggedright\arraybackslash}p{0.12\textwidth} >{\raggedright\arraybackslash}p{0.15\textwidth} >{\raggedright\arraybackslash}p{0.38\textwidth} >{\raggedright\arraybackslash}p{0.22\textwidth}}
\hline
Layer & Elements & What fixes $\hy$ there & Choices\\
\hline
$a$ (top) & $\mathcal L_a=\mu_n\setminus\mu_m$ & (F1) along each orbit of $\xi\mapsto\xi^3$, with its wrap, and (F3) from $O$ to $O^{-1}$ (Step~2) & $\prod_{i\in I}(3^{L_i}-1)$\\[3pt]
$a-1,\dots,1$ & $\mu_m\setminus\mu_{n_{\mathrm{odd}}}$ & a sign $S$, then (F4): $\hy(\eta^2)=S\,\hy(\eta)\hy(-\eta)$ (Step~3) & $2$ (the sign $S$)\\[3pt]
$0$ & $\mu_{n_{\mathrm{odd}}}$ & $f(1)=\pm1$, and (E1)--(E3) on $\mu_{n_{\mathrm{odd}}}\setminus\{1\}$, whose solutions form a $G^\tau$-torsor if $P\in G''_0$ and do not exist otherwise (Steps~4--7) & $2\,|G^\tau|$ for a fraction $1/|G^\tau|$ of the top data, none for the rest\\
\hline
\end{tabular}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[
  font=\footnotesize,
  dot/.style={circle, fill=black, inner sep=0pt, minimum size=2.6pt},
  orb/.style={draw, rounded corners=2pt, minimum width=0.74cm, minimum height=0.32cm, inner sep=0pt},
  sq/.style={-{Stealth[length=3.5pt]}, thin},
  lab/.style={anchor=west, align=left},
  side/.style={anchor=west, align=left, text width=3.6cm}
]
\def\cx{7.6}
\node[lab] at (0,4.1) {layer $4$ (top),\\ $40$ elements};
\node[lab] at (0,3.0) {layer $3$: $20$};
\node[lab] at (0,2.0) {layer $2$: $10$};
\node[lab] at (0,1.0) {layer $1$: $5$};
\node[lab] at (0,0.0) {layer $0$: $\mu_5$, $5$};
\foreach \p in {0,...,4} {
  \foreach \h in {0,1} {
    \pgfmathsetmacro{\bx}{3.15 + \p*1.86 + \h*0.80}
    \node[orb] at (\bx,4.1) {};
    \foreach \d in {0,...,3} { \node[dot] at ({\bx - 0.24 + \d*0.16},4.1) {}; }
  }
}
\foreach \p in {0,1,3} { \node[font=\scriptsize] at ({3.55 + \p*1.86},3.72) {$O,\ O^{-1}$}; }
\foreach \p in {2,4} { \node[font=\scriptsize] at ({3.55 + \p*1.86},3.72) {$-O,\ -O^{-1}$}; }
\draw (2.75,4.32) -- (2.75,4.42) -- node[above=1pt, font=\scriptsize] {case A, $\alpha=1$} (4.35,4.42) -- (4.35,4.32);
\draw (4.61,4.32) -- (4.61,4.42) -- node[above=1pt, font=\scriptsize] {case C, $\alpha\ne1$} (8.07,4.42) -- (8.07,4.32);
\draw (8.33,4.32) -- (8.33,4.42) -- node[above=1pt, font=\scriptsize] {case C, $\alpha\ne1$} (11.79,4.42) -- (11.79,4.32);
\foreach \i in {0,...,19} { \node[dot] at ({\cx - 4.18 + \i*0.44},3.0) {}; }
\foreach \i in {0,...,9}  { \node[dot] at ({\cx - 4.05 + \i*0.90},2.0) {}; }
\foreach \i in {0,...,4}  { \node[dot] at ({\cx - 3.6 + \i*1.80},1.0) {}; }
\foreach \i in {0,...,4}  { \node[dot] at ({\cx - 3.6 + \i*1.80},0.0) {}; }
\foreach \y/\z in {3.82/3.18, 2.82/2.18, 1.82/1.18, 0.82/0.18} { \draw[sq] (2.45,\y) -- (2.45,\z); }
\node[anchor=east, font=\scriptsize, align=right] at (2.4,2.5) {$\xi\mapsto\xi^2$};
\node[side] at (12.2,4.1) {$3^4-1$ choices per pair:\\ $(3^4-1)^5=80^5$};
\draw (11.95,3.15) -- (12.05,3.15) -- (12.05,0.85) -- (11.95,0.85);
\node[side] at (12.2,2.0) {a sign $S$, then (F4)\\ downwards: $2$};
\node[side] at (12.2,0.0) {$4$ ways for half of\\ the top data, none for\\ the other half};
\end{tikzpicture}
\caption{The layers of $\mu_n$ for $n=80$ (Remark~\ref{rem:n80}: $a=4$, $n_{\mathrm{odd}}=5$). An element $\xi=\zeta\alpha$ lies in layer $j$ when $\zeta$ has order $2^j$. The top layer has $40$ elements and splits into ten orbits of $\xi\mapsto\xi^3$, each of length $4$, in five inverse pairs $\{O,O^{-1}\}$. The pair with $\alpha=1$ is a block of case A ($-O=O$), and the four pairs with $\alpha\ne1$ form two blocks $\{O,O^{-1},-O,-O^{-1}\}$ of case C (Table~\ref{tab:blocks}). Squaring maps each layer above layer~$0$ onto the layer below. The proof of Theorem~\ref{thm:normfree} fixes $\hy$ from the top layer down; the right column gives the choices of Table~\ref{tab:layers}, which multiply to $4\cdot80^5$.}\label{fig:layers}
\end{figure}

\emph{Step 1 (top orbits).} If $\xi\in\mathcal L_a$ and $\xi^{-1}=\xi^{3^k}$, the $2$-parts give $\zeta^{3^k+1}=1$ with $\ord(\zeta)=2^a$, so
$3^k\equiv-1\pmod{2^a}$, which is impossible for $a\ge3$ since $\langle3\rangle=\{1,3\}$ modulo $8$. Thus no orbit on $\mathcal L_a$ is
self-inverse.

\emph{Step 2 (top data).} On an orbit $O=\{\rho^{3^k}\}$ of length $L$, (F1) gives $\hy(\rho^{3^k})=\rho^{2k3^k}\hy(\rho)^{3^k}$, and the
wrap gives $\hy(\rho)^{3^L-1}=\rho^{-2L3^L}$: there are $3^L-1$ choices of $t=\hy(\rho)$ (the polynomial $X^{3^L-1}-c$ with $c\ne0$ has distinct roots, as $3\nmid 3^L-1$). Then (F3) defines $\hy$ on
$O^{-1}$ by $\hy(\xi^{-1})=\xi^m/\hy(\xi)$, and (F1) holds there, by the computation in Step~2 of the proof of Theorem~\ref{thm:lemma8}. Let
$\mathcal D$ be the set of such top data; $|\mathcal D|=\prod_{i\in I}(3^{L_i}-1)$. Its homogeneous version $\mathcal D^0$, the set of
$\lambda\colon\mathcal L_a\to\overline{\F}_3^{\,\times}$ with (h1) and (h3) on $\mathcal L_a$, is a group of the same order.

\emph{Step 3 (descent, layers $a-1,\dots,1$).} Fix a sign $S\in\{1,-1\}$ (for a given solution, $S=\hy(-1)$). For
$1\le j(\xi)\le a-1$ both square roots $\pm\eta$ of $\xi$ lie in layer $j+1$,
and (F4) at $\eta$ defines $\hy(\xi):=S\,\hy(\eta)\hy(-\eta)$. By induction,
\begin{equation}\label{eq:descent}
\hy(\xi)=S^{2^{a-j}-1}\prod_{\rho\in\mathcal L_a,\ \rho^{2^{a-j}}=\xi}\hy(\rho)\qquad(j=j(\xi)\ge1),
\end{equation}
the $2^{a-j}$ roots all lying in $\mathcal L_a$. (F1) and (F3) pass from layer $j+1$ to layer $j$ exactly as in Theorem~\ref{thm:lemma8},
Step~3 (the odd part plays no role: $(\eta^3)^2=(\eta^2)^3$, $(-\eta)^3=-\eta^3$, $S^4=1$, $\eta^{2m}=(\eta^2)^m$). At $-1$ (layer $1$, odd
part $1$), \eqref{eq:descent} gives $\hy(-1)=S\prod_{\zeta\in\Xi_a}\hy(\zeta)$, and, pairing $\zeta$ with $\zeta^{-1}$, we get from (F3)
$\prod_{\zeta\in\Xi_a}\hy(\zeta)=\prod_{\{\zeta,\zeta^{-1}\}}\zeta^m=(-1)^{2^{a-2}}=1$ ($\zeta^m=(-1)^{n_{\mathrm{odd}}}=-1$; $a\ge3$). So $\hy(-1)=S$ for both
signs of $S$.

\emph{Step 4 (layer $0$).} For $\alpha\in\mu_{n_{\mathrm{odd}}}$ the remaining equations are (F1) and (F3) on $\mu_{n_{\mathrm{odd}}}$, and (F4) at $\alpha$ and at $-\alpha$; these two instances of (F4) both read
\[
\text{(E1)}\quad f(\alpha^2)=P(\alpha)\,f(\alpha),\qquad f:=\hy|_{\mu_{n_{\mathrm{odd}}}},\quad
P(\alpha):=S\,\hy(-\alpha)=\prod_{\rho\in\mathcal L_a,\ \rho^{2^{a-1}}=-\alpha}\hy(\rho)
\]
(by \eqref{eq:descent} with $j=1$ and $S^{2^{a-1}}=1$); $P$ does not depend on $S$. At $\alpha=1$: $P(1)=1$ (Step~3), (F3) gives
$f(1)=\pm1$, and (F1), (F4) hold, so there are $2$ choices. On $\mu_{n_{\mathrm{odd}}}\setminus\{1\}$ the equations are (E1) and
\[
\text{(E2)}\quad f(\alpha^3)=\alpha^6f(\alpha)^3,\qquad \text{(E3)}\quad f(\alpha)\,f(\alpha^{-1})=\alpha^m,
\]
and $P$ inherits from layer $1$ the laws $P(\alpha^3)=\alpha^6P(\alpha)^3$ and $P(\alpha)P(\alpha^{-1})=\alpha^m$.

\emph{Step 5 (the group $G$).} Let $G$ be the group of maps $g\colon\mu_{n_{\mathrm{odd}}}\setminus\{1\}\to\overline{\F}_3^{\,\times}$ with
$g(\alpha^3)=g(\alpha)^3$ and $g(\alpha^{-1})=g(\alpha)^{-1}$; it is finite, and the map $\tau$ given by $(\tau g)(\alpha):=g(\alpha^2)$ is an automorphism of $G$
(squaring permutes $\mu_{n_{\mathrm{odd}}}$ and commutes with cubing and inversion). Let $G'$ be the set of $f$ with (E2), (E3), and $G''$ the
set of $P$ with $P(\alpha^3)=\alpha^6P(\alpha)^3$, $P(\alpha)P(\alpha^{-1})=\alpha^m$; when non-empty, both are torsors under $G$, and
$f\mapsto\tau f/f$ maps $G'$ into $G''$. We write $G$ multiplicatively and put $(\tau-1)G:=\{\tau g/g:\ g\in G\}$ and
$G^\tau:=\{g\in G:\ \tau g=g\}$. Given $P\in G''$ and $f_0\in G'$, write $f=f_0g$ with $g\in G$. Then (E1) reads
$\tau g/g=P\,f_0/\tau f_0$. Hence the $f\in G'$ with (E1) form a $G^\tau$-torsor if $P\in G''_0:=(\tau f_0/f_0)\,(\tau-1)G$, a coset
independent of $f_0$, and there is none otherwise. The set $G'$ is non-empty: on an orbit of
$\langle3\rangle$ of length $\ell$ choose $f(\alpha)$ with $f(\alpha)^{3^\ell-1}=\alpha^{-2\ell3^\ell}$ and extend along the orbit by (E2); pair the orbits that are not
self-inverse by (E3); on a self-inverse orbit ($\alpha^{-1}=\alpha^{3^h}$, $\ell=2h$) take a root of $f(\alpha)^{3^h+1}=\alpha^{m-2h3^h}$
((E3) at $\alpha$; $3\nmid3^h+1$). This choice also satisfies the wrap condition: after raising to the power $3^h-1$ and using $3^h\equiv-1$ modulo $\ord(\alpha)$, the
exponents are $(m-2h3^h)(3^h-1)\equiv-2m-4h$ and $-2\ell\,3^\ell\equiv-4h$, which agree as $\ord(\alpha)\mid n_{\mathrm{odd}}\mid m$; and (E3) on the whole orbit then follows from (E2).
Hence $G''$ is non-empty too: it contains $\tau f_0/f_0$.

\emph{Step 6 (surjectivity).} For $\lambda\in\mathcal D^0$ put
$P_\lambda(\alpha):=\prod_{\rho\in\mathcal L_a,\ \rho^{2^{a-1}}=-\alpha}\lambda(\rho)$, the homogeneous version of $P$; it lies in
$G$ by (h1) and (h3). The homomorphism $\Pi\colon \mathcal D^0\to G$, $\lambda\mapsto P_\lambda$, is onto. Indeed
$P_\lambda(\alpha)=\widetilde P_\lambda(\beta)$ with $\beta:=\alpha^{2^{-(a-1)}}\in\mu_{n_{\mathrm{odd}}}$ and
$\widetilde P_\lambda(\beta):=\prod_{\zeta\in\Xi_a}\lambda(\zeta\beta)$, and
$\beta\leftrightarrow\alpha$ commutes with cubing and inversion. Fix $\beta_0\in\mu_{n_{\mathrm{odd}}}\setminus\{1\}$, let $\ell$ be the length of its
$\langle3\rangle$-orbit, and let $O$ be the top orbit of $\rho_0:=\zeta_0\beta_0$ with $\zeta_0\in\Xi_a$ (length $L$, $\ell\mid L$). Put $\lambda=1$ on every top orbit except
$O$ and $O^{-1}$, and $\lambda(\rho_0)=t$ with $t\in\mu_{3^L-1}$. The elements of $O$ over $\beta_0$ (that is, with odd part $\beta_0$) are $\rho_0^{3^{j\ell}}$, $j<L/\ell$, so their product
is $s:=t^{(3^L-1)/(3^\ell-1)}$, which runs over all of $\mu_{3^\ell-1}$.
(i) If the orbit of $\beta_0$ is not self-inverse, $O^{-1}$ lies over the inverse orbit, and $\widetilde P_\lambda(\beta_0)=s$ runs over
$\mu_{3^\ell-1}$, the set of values of the $g\in G$ at $\beta_0$.
(ii) If it is self-inverse, say $\beta_0^{-1}=\beta_0^{3^h}$ with $\ell=2h$, then $O^{-1}$ also contains elements over $\beta_0$, namely the inverses of the
$\rho_0^{3^{h+j\ell}}$. They contribute $s^{-3^h}$, and they lie in an orbit other than $O$, since $O^{-1}\ne O$ by Step~1. So
$\widetilde P_\lambda(\beta_0)=s^{1-3^h}$, which runs over $\mu_{3^h+1}$. This is again the set of values at
$\beta_0$ of the $g\in G$, since every $g\in G$ satisfies $g(\beta_0)^{-1}=g(\beta_0)^{3^h}$.
For such $\lambda$, $\widetilde P_\lambda$ is $1$ off the orbit of $\beta_0$ and its inverse, and $g\in G$ is determined by its values at one $\beta_0$ in each
$\langle3,-1\rangle$-orbit; as $\Pi$ is a homomorphism, its image contains a generating set of $G$, so $\Pi$ is onto.

\emph{Step 7 (count).} Consider first the homogeneous laws; here $S$ stands for $\lambda(-1)=\pm1$. Then
$\lambda\in\mathcal D^0$ and $S$ determine layers $a-1,\dots,1$ (Step~3). In the homogeneous
case we may take $f_0=1$, so $G''_0=(\tau-1)G$; thus $\lambda$ extends if and only if $P_\lambda\in(\tau-1)G$, and then in exactly $|G^\tau|$ ways on $\mu_{n_{\mathrm{odd}}}\setminus\{1\}$, times $2$ at $\alpha=1$, times
$2$ for $S$. As $\Pi$ is onto, the number of $\lambda$ with $P_\lambda\in(\tau-1)G$ is $|\mathcal D^0|\,|(\tau-1)G|/|G|=|\mathcal D^0|/|G^\tau|$
(as $|(\tau-1)G|\,|G^\tau|=|G|$). Hence $|K_n|=4\,|G^\tau|\,|\mathcal D^0|/|G^\tau|=4\prod_{i\in I}(3^{L_i}-1)$. To see that $\mathrm{NF}(n)$ is not empty, fix $S$; as the top data vary, the inhomogeneous $P$ runs through a coset of $\Pi(\mathcal D^0)=G$ in $G''$, which is all of $G''$ (non-empty by Step~5); so some
top data give $P\in G''_0$, and then $f$ exists (Step~5). Hence $|\mathrm{NF}(n)|=|K_n|$.\qed

\begin{proposition}[arbitrary shift $\sigma$]\label{prop:allsigma}
Let $\sigma$ be a divisor of $n$. If $\sigma$ is even, the norm-free system with shift $\sigma$ (Definition~\ref{def:normfree}) has
exactly $4\prod_{i\in I}(3^{L_i}-1)$ solutions. If $\sigma$ is odd, it has none.
\end{proposition}

\begin{proof}
As in Proposition~\ref{prop:fourier}, $y\mapsto\hy$ identifies the solutions with the functions satisfying (F3), (F4) and
(F1$_\sigma$) $\hy(\xi^3)=\xi^{3\sigma}\hy(\xi)^3$; in the converse, $y_t^{3^{n/\sigma}}=y_{t+n}=y_t$. The homogeneous laws (h1),
(h3), (h4) do not involve $\sigma$, so $K_n$ and Steps~1, 6 and~7 are unchanged; we check that the other steps still close for even
$\sigma$. Step~2: the iterate is $\hy(\rho^{3^k})=\rho^{\sigma k3^k}\hy(\rho)^{3^k}$, and the wrap $\hy(\rho)^{3^L-1}=\rho^{-\sigma L3^L}$
again has $3^L-1$ roots. Step~3: one layer down, (F1$_\sigma$) becomes $\hy(\xi^3)=(-1)^{\sigma}S^4\xi^{3\sigma}\hy(\xi)^3$, which is
(F1$_\sigma$) since $\sigma$ is even and $S^2=1$. Step~4: (E2) and the law of $P$ become $f(\alpha^3)=\alpha^{3\sigma}f(\alpha)^3$
and $P(\alpha^3)=\alpha^{3\sigma}P(\alpha)^3$, as $(-\alpha)^{3\sigma}=\alpha^{3\sigma}$, and $f\mapsto\tau f/f$ still maps $G'$ into
$G''$. Step~5: on a self-inverse orbit take a root of
$f(\alpha)^{3^h+1}=\alpha^{m-\sigma h3^h}$; after raising it to the power $3^h-1$, the exponents are $-2m-2\sigma h$ and $-2\sigma h$, which agree
as $\ord(\alpha)\mid m$. For odd $\sigma$, (L1) gives $S^3=\sum_t(-1)^ty_{t+\sigma}=-S$, while (F3) at $-1$ gives $S^2=(-1)^m=1$; so
$S=S^3=-S$, hence $S=0$, a contradiction.
\end{proof}

\begin{remark}[$n=80$]\label{rem:n80}
Here $a=4$ and $n_{\mathrm{odd}}=5$; $n=80$ is the smallest $n>8$ in Xia's range with $p$ prime ($p=6481$). Over $\alpha=1$ there are two top orbits of length $4$ (one pair), and over $\alpha\ne1$ eight (four
pairs), so $|\mathcal D|=(3^4-1)^5=80^5$. On layer $0$, $\mu_5\setminus\{1\}$ is one orbit of $\langle2\rangle=\langle3\rangle=(\mathbb Z/5)^\times$; $G$ consists of the $g$ with
$g(\beta)\in\mu_{80}$, $g(\beta)^{-1}=g(\beta)^9$, so $|G|=10$, and $G^\tau=\{\pm1\}$. The extendable top data satisfy $P(\alpha)^5=\alpha^2$, which holds for half of the $10$ possible values of $P(\alpha)$. (For
$f_0\in G'$, (E2) and (E3) give $f_0(\alpha)^{10}=\alpha^{-1}$ and $\tau f_0/f_0=f_0^{\,6}$, and $(\tau-1)G=\{g:\ g^5=1\}$.)
Each such top datum extends in $2$ ways at $\alpha\ne1$, so the count is $80^5\cdot\frac12\cdot2\cdot4=4\cdot80^5$, as the theorem says.
\end{remark}

\section{The two norm conditions for general \texorpdfstring{$n$}{n}}\label{sec:8e}
This section proves Theorem~\ref{thm:B}. A fibre is not a linear space, so we place it in an $\F_3$-vector space $V$ with one
summand for each block. On $V$ the substitution $y\mapsto y^{(u)}$ becomes an $\F_3$-linear involution $T$, and we extend the
top data linearly to all of $V$ (the formal top function in the proof of Theorem~\ref{thm:8e}(d)). Throughout,
$n=2^an_{\mathrm{odd}}$ with $a\ge3$, $n_{\mathrm{odd}}$ odd and $3\nmid n$, as in Theorem~\ref{thm:normfree}, and
$u:=1+m$. The lower layers make up $\mu_m=\{\xi:\xi^m=1\}$ and the top layer is $\mathcal L_a=\{\xi:\xi^m=-1\}$; so, as in
Remark~\ref{rem:decouple}, $y_j^+=n^{-1}\sum_{\xi\in\mu_m}\hy(\xi)\xi^{-j}$ and $y_j^-=n^{-1}\sum_{\xi\in\mathcal L_a}\hy(\xi)\xi^{-j}$.
For a sequence $y$ put $y^{(u)}_t:=y_{ut}$.

\subsection{Blocks and fibres}
For each orbit $O$ of $\xi\mapsto\xi^3$ on $\mathcal L_a$ fix $\rho_O\in O$, let $L=|O|$, and put
\[
c_O:=\rho_O^{-2L},\qquad V_O:=\{t\in\overline{\F}_3:\ t^{3^L}=c_O\,t\},
\]
an $\F_3$-space of dimension $L$. By Step~2 of the proof of Theorem~\ref{thm:normfree}, the top data of a solution on $O$ are
$\hy(\rho_O^{3^k})=\rho_O^{2k3^k}t^{3^k}$ with $t=\hy(\rho_O)\in V_O\setminus\{0\}$ (as $\rho_O^{3^L}=\rho_O$), and (F3) gives
$\hy(\xi^{-1})=-1/\hy(\xi)$ on $\mathcal L_a$. Since $-\xi=\xi^u$, the map $\xi\mapsto-\xi$ permutes the orbits. As in the introduction, an orbit $O$ is of
\emph{case A} if $-O=O$, of \emph{case B} if $-O=O^{-1}$, and of \emph{case C} otherwise. Its \emph{block} is $\{O,O^{-1}\}$ in cases A
and B, and $\{O,O^{-1},-O,-O^{-1}\}$ in case C; let $\mathcal A$, $\mathcal B$, $\mathcal C$ be the sets of blocks of each case, and $b:=|\mathcal B|$. In cases
A and B, $L$ is even (see the proof of Theorem~\ref{thm:8e}(c)) and we put $q_O:=3^{L/2}$.
\begin{itemize}
\item Case A: $-\rho_O=\rho_O^{q_O}$; put $\iota_O:=\rho_O^{Lq_O}$. The block parameter is $t\in V_O$, its \emph{$\nu$-datum} is
$\nu_O:=\hy(\rho_O)\hy(-\rho_O)=\iota_O t^{1+q_O}$, and $T(t):=\iota_O t^{q_O}$.
\item Case B: $-\rho_O=\rho_O^{-q_O}$. Here $\hy(\rho_O)\hy(-\rho_O)=-\rho_O^{-Lq_O}t^{1-q_O}$, and the $\nu$-datum is the coset
$t\,\F_{q_O}^\times$. On a coset $t_0\F_{q_O}^\times$ write $t=t_0x$ and $\hy(\rho_O^{-1})=-t_0^{-1}x'$, so that (F3) reads $xx'=1$; the
block parameter is $(x,x')\in\F_{q_O}^2$, the actual top data lie on the hyperbola $xx'=1$, and $T(x,x'):=(\delta_Ox',\,x/\delta_O)$ with $\delta_O:=-\rho_O^{-Lq_O}t_0^{-1-q_O}$. The substitution $y\mapsto y^{(u)}$ acts on $x$ by $x\mapsto\delta_O/x$ (proof of Theorem~\ref{thm:8e}(c)), which is not linear. With the second coordinate $x'=1/x$, it is the restriction of the linear map $T$ to the hyperbola.
\item Case C: put $\rho_{-O}:=-\rho_O$, so $V_{-O}=V_O$. The block parameter is $(t,t')=(\hy(\rho_O),\hy(-\rho_O))\in V_O^2$, its
$\nu$-datum is $\nu_O:=tt'$, and $T(t,t'):=(t',t)$.
\end{itemize}
Let $V$ be the direct sum of the block parameter spaces (for case B, with $t_0$ fixed). For $n=2^e$ with $e\ge4$ there is one block, of case A,
with $q_O=q$, $\iota_O=\iota$ and $c_O=-1$, so $V_O$ and $T$ are the $V$ and $T$ of Theorem~\ref{thm:decoupling}, and $\nu_O=\iota\nu$. Table~\ref{tab:cases} summarizes the three cases.

\begin{table}[ht]
\caption{The three cases of blocks. The last two columns give the factor that a block contributes to the size $\Phi$ of a non-empty fibre
(Theorem~\ref{thm:8e}(c)) and to the number of non-empty fibres. The number of non-empty fibres is $4$ times the product of the
last column, and the bound of Corollary~\ref{cor:8e} is $16$ times that product.}\label{tab:cases}
\small
\setlength{\tabcolsep}{4pt}
\begin{tabular}{llllllll}
\hline
Case & Condition & \begin{tabular}[b]{@{}l@{}}Occurs\\ only if\end{tabular} & Parameter & $\nu$-datum & $T$ & \begin{tabular}[b]{@{}l@{}}Factor\\ in $\Phi$\end{tabular} & \begin{tabular}[b]{@{}l@{}}Factor in\\ fibre count\end{tabular}\\
\hline
A & $-O=O$ & $a\ge4$ & $t\in V_O$ & $\iota_Ot^{1+q_O}$ & $t\mapsto\iota_Ot^{q_O}$ & $q_O+1$ & $q_O-1$\\
B & $-O=O^{-1}$ & $a=3$ & $(x,x')\in\F_{q_O}^2$ & $t\,\F_{q_O}^\times$ & $(x,x')\mapsto(\delta_Ox',x/\delta_O)$ & $q_O-1$ & $q_O+1$\\
C & otherwise & $n_{\mathrm{odd}}>1$ & $(t,t')\in V_O^2$ & $tt'$ & $(t,t')\mapsto(t',t)$ & $3^L-1$ & $3^L-1$\\
\hline
\end{tabular}
\end{table}

\begin{theorem}\label{thm:8e}
Let $n=2^an_{\mathrm{odd}}$ with $a\ge3$, $n_{\mathrm{odd}}$ odd and $3\nmid n$.
\begin{enumerate}
\item[(a)] The map $y\mapsto y^{(u)}$ is an involution of $\mathrm{NF}(n)$ and of the solution set of \eqref{eq:xia12} with $\sigma=2$.
It preserves $S$ and $\hy$ on $\mu_m$, satisfies $\widehat{y^{(u)}}(\xi)=\hy(-\xi)$ on $\mathcal L_a$, preserves $y_0$, and sends $y_1$ to
$\overline{y_1}$.
\item[(b)] For $a\ge4$ only cases A and C occur; for $a=3$ only cases B and C.
\item[(c)] In each case $T$ is an $\F_3$-linear involution of the block parameter space, preserves the $\nu$-datum (in case B, preserves $xx'$),
and is the action of $y\mapsto y^{(u)}$. The values of $\hy$ on $\mu_m$ depend only on the $\nu$-data, on $S$ and on
$f:=\hy|_{\mu_{n_{\mathrm{odd}}}}$, and the equations for $f$ depend on the top data only through the $\nu$-data. Call the set of solutions of the norm-free system with given $\nu$-data, $S$ and $f$ a \emph{fibre}. A non-empty
fibre is in bijection, through its top data, with the set of all top data with these $\nu$-data. Every non-empty fibre
has
\[
\Phi:=\prod_{\mathcal A}(q_O+1)\prod_{\mathcal B}(q_O-1)\prod_{\mathcal C}(3^L-1)
\]
elements, and there are $|\mathrm{NF}(n)|/\Phi=4\prod_{\mathcal A}(q_O-1)\prod_{\mathcal B}(q_O+1)\prod_{\mathcal C}(3^L-1)$ non-empty fibres.
\item[(d)] Fix a fibre, and let $V_+$ and $V_-$ be the eigenspaces of $T$, so that $V=V_+\oplus V_-$. There are $\F_3$-linear maps $\mathcal Y_0,\mathcal Y_1\colon
V\to F$, with $\mathcal Y_0$ injective on $V_+$ and $\mathcal Y_1$ injective on $V_-$, such that every point $v=v_++v_-$ of the fibre
has $y_0^-=\mathcal Y_0(v_+)$ and $y_1^-=\mathcal Y_1(v_-)$.
\end{enumerate}
\end{theorem}

These fibres are those of Theorem~\ref{thm:B}: a fibre is the set of solutions with given values of $\hy$ on $\mu_m$, since by (c)
these values are fixed by the
$\nu$-data, $S$ and $f$; conversely they give $S=\hy(-1)$, $f$, and the $\nu$-data, as $\hy(\rho_O)\hy(-\rho_O)=S\,\hy(\rho_O^2)$
(in case B this product fixes $t^{1-q_O}$, hence the coset $t\F_{q_O}^\times$).

\begin{corollary}\label{cor:8e}
Let $n\equiv8\pmod{24}$. Each fibre contains at most $4$ solutions of \eqref{eq:xia12} with $\sigma=2$; if it contains any, they form one
orbit of the group generated by $T$ and $v\mapsto-v$, so there are $0$, $2$ or $4$ of them. Hence \eqref{eq:xia12} with $\sigma=2$ has
at most
\[
16\prod_{\mathcal A}(q_O-1)\prod_{\mathcal B}(q_O+1)\prod_{\mathcal C}(3^L-1)\ \le\ 16\,(4/3)^{b}\,3^{n/8}
\]
solutions.
\end{corollary}
For $16\mid n$ there is no case-B block, and the bound is less than $16\cdot3^{n/8}$, compared with $|\mathrm{NF}(n)|<4\cdot3^{n/4}$
(Theorem~\ref{thm:normfree}). For $n=2^e$ with $e\ge5$ odd it is the bound $16(q-1)$ of Corollary~\ref{cor:decoupling}. For $n=8$ (one case-B block,
$L=2$) the bound $64$ exceeds $|\mathrm{NF}(8)|=32$. Table~\ref{tab:blocks} shows the blocks, $|\mathrm{NF}(n)|$ and the bound for
the five smallest $n$ in Xia's range.

\begin{table}[ht]
\caption{Blocks (case: orbit length $L$), $|\mathrm{NF}(n)|$ (Theorem~\ref{thm:normfree}) and the bound of
Corollary~\ref{cor:8e}. Of these five values, only $n=8$ and $n=80$ make $p=n^2+n+1$ prime, and a counterexample needs $n\ge2\cdot10^{11}$. For $n=80$ the $\sigma$ of $n$ (Section~\ref{sec:xia}) is $10$, not $2$, so the bound
does not apply to a plane of order $80$.}\label{tab:blocks}
\small
\begin{tabular}{rrlrr}
\hline
$n$ & $a$ & blocks & $|\mathrm{NF}(n)|$ & bound\\
\hline
$8$ & $3$ & B: $2$ & $32$ & $64$\\
$32$ & $5$ & A: $8$ & $26\,240$ & $1\,280$\\
$56$ & $3$ & B: $2$, $6$, $6$ & $16\,959\,488$ & $50\,176$\\
$80$ & $4$ & A: $4$; C: $4$, $4$ & $13\,107\,200\,000$ & $819\,200$\\
$104$ & $3$ & B: $2$; C: $6$, $6$ & $8\,988\,257\,288\,192$ & $33\,918\,976$\\
\hline
\end{tabular}
\end{table}

\subsection{Proofs}
\begin{proof}[Proof of Theorem~\ref{thm:8e}]
(a) $u^2=1+2m+m^2\equiv1\pmod n$, as $2m=n$ and $m^2=n\cdot n/4$; so $u$ is a unit and $y\mapsto y^{(u)}$ is an involution. As $um\equiv m$,
$y^{(u)}_ty^{(u)}_{t+m}=y_{ut}y_{ut+m}$, so (L2) is preserved; (L1) is preserved as $2u\equiv2$. In Fourier form $\widehat{y^{(u)}}(\xi)=\hy(\xi^u)$,
and (F1), (F3), (F4) are preserved: $\xi^{6u}=\xi^6$, $\xi^{um}=\xi^m$, $(-\xi)^u=-\xi^u$ ($u$ odd), and $\hy((-1)^u)=S$. By
Proposition~\ref{prop:fourier}, $\mathrm{NF}(n)$ is preserved. Now $\xi^u=\xi\cdot\xi^m$ is $-\xi$ on $\mathcal L_a$ and $\xi$ on $\mu_m$.
The value $y_0=n^{-1}\sum_\xi\hy(\xi)$ is preserved, as $\xi\mapsto-\xi$ permutes $\mathcal L_a$, and $y^{(u)}_1=y_{1+m}=\overline{y_1}$.

(b) $-O=O^{-1}$ means $-\rho_O=\rho_O^{-3^k}$ for some $k$, that is, $u\equiv-3^k$ modulo $\ord(\rho_O)$, a multiple of $2^a$. As
$m\equiv2^{a-1}\pmod{2^a}$, this gives $3^k\equiv-1-2^{a-1}\pmod{2^a}$, hence $3^k\equiv7\pmod8$ when $a\ge4$, which is impossible since
$\langle3\rangle=\{1,3\}$ modulo $8$. For $a=3$, case A needs $3^k\equiv1+m\equiv5\pmod8$, which is impossible too.

(c) We treat case B last. \emph{Case A.} Let $-\rho_O=\rho_O^{3^h}$ with $0<h<L$. Then $\rho_O^{3^{2h}}=(-\rho_O)^{3^h}=-\rho_O^{3^h}=\rho_O$, so $L\mid2h$, and
$2h=L$. Hence
\begin{equation}\label{eq:8e-A}
\rho_O^{q_O-1}=-1 .
\end{equation}
Then $\hy(-\rho_O)=\hy(\rho_O^{3^h})=\rho_O^{Lq_O}t^{q_O}=T(t)$, so $T$ is the action of $y\mapsto y^{(u)}$ on $t$. As $\rho_O^{3^L}=\rho_O$,
we have $\iota_O^{3^L}=\iota_O$, and $c_O^{q_O-1}=(\rho_O^{q_O-1})^{-2L}=1$ by \eqref{eq:8e-A}; so
$(Tt)^{3^L}=\iota_O(c_Ot)^{q_O}=c_O\,Tt$, and $T$ maps $V_O$ into $V_O$. Next $\iota_O^{1+q_O}c_O=\rho_O^{L(q_O+q_O^2-2)}=
\rho_O^{L(q_O-1)}=1$ ($q_O^2=3^L\equiv1$ modulo $\ord(\rho_O)$, and $L$ is even), so $T^2t=\iota_O^{1+q_O}t^{3^L}=t$, and
$\nu_O(Tt)=\iota_O^{1+q_O}c_O\cdot\iota_Ot^{1+q_O}=\nu_O(t)$.

\emph{Case C.} $V_{-O}=V_O$, as $(-\rho_O)^{-2L}=c_O$; the swap is the action of $y\mapsto y^{(u)}$, since $\widehat{y^{(u)}}(\rho_O)=\hy(-\rho_O)$,
and it preserves $tt'$.

\emph{Case B.} Let $-\rho_O=\rho_O^{-3^g}$ with $0<g<L$. Raising to the power $-3^g$ gives $\rho_O^{3^{2g}}=\rho_O$, so $L\mid2g$; and
$L\nmid g$, since otherwise $-\rho_O=\rho_O^{-1}$ and $\rho_O$ would have order $4$, while its order is a multiple of $2^a\ge8$. Hence $2g=L$, and
\begin{equation}\label{eq:8e-B}
\rho_O^{1+q_O}=-1 .
\end{equation}
By (F3), $\hy(-\rho_O)=\hy(\rho_O^{-q_O})=-1/\hy(\rho_O^{q_O})=-\rho_O^{-Lq_O}t^{-q_O}$, which gives the formula for $\hy(\rho_O)\hy(-\rho_O)$.
The level sets of $t\mapsto\hy(\rho_O)\hy(-\rho_O)$ on $V_O\setminus\{0\}$ are the cosets $t_0\F_{q_O}^\times$, and there are $(3^L-1)/(q_O-1)=q_O+1$ of them. With $t=t_0x$, the map $y\mapsto y^{(u)}$
sends $x$ to $\hy(-\rho_O)/t_0=\delta_O/x$, that is, $(x,x')\mapsto(\delta_Ox',x/\delta_O)$ on the hyperbola. Moreover
$\delta_O\in\F_{q_O}$ for every $t_0\in V_O\setminus\{0\}$: by $t_0^{3^L-1}=c_O$,
$\delta_O^{q_O-1}=\rho_O^{-Lq_O(q_O-1)}c_O^{-1}=\rho_O^{L(q_O+1)}=1$, using $q_O^2\equiv1$ modulo $\ord(\rho_O)$, \eqref{eq:8e-B} and $L$
even. The formula for $T$ gives $T^2=\mathrm{id}$, and $T$ preserves $xx'$.

\emph{Lower layers.} Every $\xi$ in layer $a-1$ is $\rho^2$ for exactly one pair $\pm\rho$ in $\mathcal L_a$, and $\pm\rho$ lie in one
block. (F4) gives $\hy(\rho^2)=S\,\hy(\rho)\hy(-\rho)$, and for $\rho=\rho_O^{3^k}$,
\[
\hy(\rho)\hy(-\rho)=
\begin{cases}
\rho_O^{2k3^k(1+q_O)}\,\nu_O^{3^k} & \text{(case A)},\\
\rho_O^{4k3^k}\,\nu_O^{3^k} & \text{(case C)},\\
-\rho_O^{2k3^k-2(k+g)3^{k+g}}\,\bigl(t^{1-q_O}\bigr)^{3^k} & \text{(case B)},
\end{cases}
\]
the last one constant on a coset $t_0\F_{q_O}^\times$. On $O^{-1}$ the products are the inverses of these, as
$\hy(\rho^{-1})\hy(-\rho^{-1})=1/(\hy(\rho)\hy(-\rho))$. Hence the values of $\hy$ on layer $a-1$ are functions of the $\nu$-data and $S$, and so are those on layers
$a-2,\dots,1$, by \eqref{eq:descent}. On layer $0$, the equations are (E1)--(E3) of Step~4 of the proof of Theorem~\ref{thm:normfree};
(E2) and (E3) do not involve the top data, and in (E1), $P(\alpha)$ is the product of $\hy(\rho)$ over the $\rho\in\mathcal L_a$ with
$\rho^{2^{a-1}}=-\alpha$; this set contains $-\rho$ with $\rho$, so $P$ is a product of values $\hy(\rho)\hy(-\rho)$, a function of the
$\nu$-data. Hence, for $\nu$-data, $S$ and $f$ that occur, all top data with these $\nu$-data give solutions, and the top data
determine them: the fibre is the set of $v$ with $\nu_O(v)=\nu_O$ for every block of case A or C and $xx'=1$ for every block of case B. Its size is a product over the blocks. In case A, $V_O\setminus\{0\}=t_1\F_{3^L}^\times$
for any non-zero $t_1\in V_O$, and $t\mapsto\iota_Ot^{1+q_O}$ is $\iota_Ot_1^{1+q_O}$ times the norm from $\F_{3^L}$ to $\F_{q_O}$, whose
level sets on $\F_{3^L}^\times$ have $q_O+1$ elements. In case C, $t$ is free in $V_O\setminus\{0\}$ and $t'=\nu_O/t$: $3^L-1$ elements. In case B, the coset has
$q_O-1$ elements. As $\mathrm{NF}(n)$ is the disjoint union of the fibres, Theorem~\ref{thm:normfree} gives their number.

(d) Fix a fibre. For $v\in V$ define the \emph{formal top function} $\mathrm{top}_v$ on $\mathcal L_a$: on $O$ by
$\mathrm{top}_v(\rho_O^{3^k}):=\rho_O^{2k3^k}t^{3^k}$ (with $t'$ on $-O$ in case C, and $t=t_0x$ in case B), and on $O^{-1}$ by
$\mathrm{top}_v(\rho_O^{-3^k}):=-\rho_O^{-2k3^k}(t^*)^{3^k}$, with the \emph{linear} formal inverse
\[
t^*:=\iota_Ot^{q_O}/\nu_O\ \ \text{(case A)},\qquad t^*:=t'/\nu_O,\ \ t'^*:=t/\nu_O\ \ \text{(case C)},\qquad t^*:=t_0^{-1}x'\ \ \text{(case B)}.
\]
On the fibre, $t^*=t^{-1}$ and $\mathrm{top}_v=\hy$ on $\mathcal L_a$. The map $v\mapsto\mathrm{top}_v$ is $\F_3$-linear. Put
$y^-_s(v):=n^{-1}\sum_{\xi\in\mathcal L_a}\mathrm{top}_v(\xi)\xi^{-s}$, $\mathcal Y_0(v):=y^-_0(v)$ and $\mathcal Y_1(v):=y^-_1(v)$.

(P1) \emph{$\mathrm{top}_v$ satisfies (F1) on $\mathcal L_a$ for every $v\in V$.} Along each orbit this holds by construction; the wraps
need $t^{3^L}=c_Ot$ on $O$ and $(t^*)^{3^L}=c_O^{-1}t^*$ on $O^{-1}$. In case A, $\nu_O^{q_O}=\iota_O^{q_O}c_Ot^{1+q_O}=\iota_O^{q_O-1}c_O\nu_O$
gives $(t^*)^{q_O}=\iota_Ot/\nu_O$, and then $(t^*)^{3^L}=\iota_O^{q_O}t^{q_O}/(\iota_O^{q_O-1}c_O\nu_O)=c_O^{-1}t^*$. In case C,
$(t'/\nu_O)^{3^L}=c_Ot'/(c_O^2\nu_O)$. In case B, $x,x'\in\F_{q_O}\subseteq\F_{3^L}$. Consequently, as $n^{-1}\in\F_3$ and $\xi\mapsto\xi^3$
permutes $\mathcal L_a$, $\phi(y^-_s(v))=y^-_{s+2}(v)$ for all $s$; and $y^-_{s+m}(v)=-y^-_s(v)$, as $\xi^{-m}=-1$ on $\mathcal L_a$. So
$\phi^m$ fixes $y^-_s(v)$: the values $\mathcal Y_0(v)$, $\mathcal Y_1(v)$ lie in $F$ for every $v\in V$, not only on the fibre.

(P2) \emph{$\mathrm{top}_{Tv}(\xi)=\mathrm{top}_v(-\xi)$ for all $\xi\in\mathcal L_a$ and $v\in V$.} By the wraps of (P1), both formulas
defining $\mathrm{top}_v$ are $L$-periodic in $k$ (for instance $\rho_O^{2(k+L)3^{k+L}}(c_Ot)^{3^k}=\rho_O^{2k3^k}t^{3^k}$), so they may be
used at indices $k+h$, $k+g\ge L$. In case C, (P2) is the definition of the swap. In case A, on $O$:
$\mathrm{top}_{Tv}(\rho_O^{3^k})=\rho_O^{2k3^k}\iota_O^{3^k}t^{3^{k+h}}$ and $\mathrm{top}_v(-\rho_O^{3^k})=\mathrm{top}_v(\rho_O^{3^{k+h}})=
\rho_O^{2(k+h)3^{k+h}}t^{3^{k+h}}$; with $\iota_O=\rho_O^{2h3^h}$ the exponents differ by $2k3^k(q_O-1)$, and
$\rho_O^{2k3^k(q_O-1)}=1$ by \eqref{eq:8e-A}. On $O^{-1}$: $\iota_O^{1+q_O}c_O=1$ gives $(Tt)^*=t/\nu_O$, and $(t^*)^{q_O}=\iota_Ot/\nu_O$;
so $\mathrm{top}_{Tv}(\rho_O^{-3^k})=-\rho_O^{-2k3^k}(t/\nu_O)^{3^k}$ and $\mathrm{top}_v(-\rho_O^{-3^k})=\mathrm{top}_v(\rho_O^{-3^{k+h}})
=-\rho_O^{-2(k+h)3^{k+h}}\iota_O^{3^k}(t/\nu_O)^{3^k}$, and
\[
-2(k+h)3^{k+h}+2h3^h3^k=-2k3^kq_O=-2k3^k-2k3^k(q_O-1)
\]
shows that the two values agree. In case B, on $O$: $\mathrm{top}_{Tv}(\rho_O^{3^k})=\rho_O^{2k3^k}(t_0\delta_Ox')^{3^k}$, while
$-\rho_O^{3^k}=\rho_O^{-3^{g+k}}\in O^{-1}$ gives $\mathrm{top}_v(-\rho_O^{3^k})=-\rho_O^{-2(g+k)3^{g+k}}t_0^{-3^{g+k}}x'^{3^k}$. With
$\delta_O^{3^k}=-\rho_O^{-Lq_O3^k}t_0^{-3^k-3^{g+k}}$ both have the form $-\rho_O^{\varepsilon}t_0^{-3^{g+k}}x'^{3^k}$, with exponents $\varepsilon$ that differ by
$2k3^k(1+q_O)$; so the two values agree by \eqref{eq:8e-B}. On $O^{-1}$: $\mathrm{top}_{Tv}(\rho_O^{-3^k})=-\rho_O^{-2k3^k}(t_0^{-1}x/\delta_O)^{3^k}$, while $-\rho_O^{-3^k}=\rho_O^{3^{g+k}}\in O$ gives
$\mathrm{top}_v(-\rho_O^{-3^k})=\rho_O^{2(g+k)3^{g+k}}t_0^{3^{g+k}}x^{3^k}$ (as $x\in\F_{q_O}$); with $\delta_O^{-3^k}=-\rho_O^{Lq_O3^k}t_0^{3^k+3^{g+k}}$ both are
$\rho_O^{\varepsilon'}t_0^{3^{g+k}}x^{3^k}$, and again the exponents $\varepsilon'$ differ by $2k3^k(1+q_O)$, so the two values agree.

(P3) \emph{$v\mapsto\mathrm{top}_v$ is injective}: $\mathrm{top}_v(\rho_O)=t$, $\mathrm{top}_v(-\rho_O)=t'$ in case C, and in case B
$\mathrm{top}_v(\rho_O)=t_0x$ and $\mathrm{top}_v(\rho_O^{-1})=-t_0^{-1}x'$.

\emph{Separation.} By (P2), $\mathcal Y_0(Tv)=\mathcal Y_0(v)$ and $\mathcal Y_1(Tv)=n^{-1}\sum_\xi\mathrm{top}_v(-\xi)\xi^{-1}=-\mathcal Y_1(v)$.
For $v\in V_-$ this gives $\mathcal Y_0(v)=\mathcal Y_0(Tv)=-\mathcal Y_0(v)$, so $\mathcal Y_0(V_-)=0$ (characteristic $3$); likewise
$\mathcal Y_1(V_+)=0$. Hence $y_0^-=\mathcal Y_0(v_+)$ and $y_1^-=\mathcal Y_1(v_-)$ for every point $v$ of the fibre.

\emph{Injectivity.} If $\mathcal Y_0(v)=\mathcal Y_1(v)=0$, then $y^-_s(v)=0$ for every $s$ by (P1), so $\mathrm{top}_v=0$ (inverse Fourier
transform of a function supported on $\mathcal L_a$), so $v=0$ by (P3). For $v\in V_+$, $\mathcal Y_1(v)=0$ already, so
$\mathcal Y_0(v)=0$ forces $v=0$. Likewise $\mathcal Y_1$ is injective on $V_-$.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:8e}]
For $n\equiv8\pmod{24}$ the solutions of \eqref{eq:xia12} with $\sigma=2$ are the points of $\mathrm{NF}(n)$ with $\Nm(y_0)=\Nm(y_1)=-1$
(Corollary~\ref{cor:normfree}). In a fibre $y_0^+$ is fixed (it depends only on $\hy$ on $\mu_m$), so $\Nm(y_0)=(y_0^+)^2-(y_0^-)^2=-1$
leaves two values $\pm w_0$ for $y_0^-$, and by Theorem~\ref{thm:8e}(d) $v_+$ is one of two values $\pm x_0$; likewise $v_-$. Hence a fibre
contains at most $4$ solutions. Both norms are invariant under $T$ ($y_0$ is preserved, $y_1\mapsto\overline{y_1}$ and
$\Nm(\overline{y_1})=\Nm(y_1)$) and under $v\mapsto-v$ ($y_j^-\mapsto-y_j^-$, $y_j^+$ preserved), and both maps preserve the fibre (case A:
$(-1)^{1+q_O}=1$; case C: $(-t)(-t')=tt'$; case B: $(-x)(-x')=xx'$). So the solutions in a fibre, if any, form one orbit. Multiplying the bound $4$ by the number of non-empty fibres (Theorem~\ref{thm:8e}(c)) gives the bound. For the inequality, $n/4=\sum_{\mathcal A}L+\sum_{\mathcal B}L+2\sum_{\mathcal C}L$, and
$q_O+1\le\frac43q_O$ as $L\ge2$.
\end{proof}

\section{Other characteristics}\label{sec:otherprimes}

Xia's system \eqref{eq:xia12} is the case $r=3$ of a family: for every prime $r\nmid pn$ Xia's Theorem~3.4(b) gives a system over a
finite field of characteristic $r$. We first treat $r=5$ for $n$ a power of $2$. A non-Desarguesian flag-transitive plane of order $2^e$
also gives a solution of the system \eqref{eq:xia125} below (Proposition~\ref{prop:r5system}), so the solvability of \eqref{eq:xia125}
is another necessary condition for such a plane. The solutions of the norm-free system in characteristic $5$ are again given by one
parameter and two binary choices, and the norm equation becomes a \emph{single} condition, on $y_0$ alone (Corollary~\ref{cor:r5norm}).
The Fourier form for $r=5$ carries over to every prime $r$. For $8\mid n$, Section~\ref{sec:L9r} counts the solutions of the norm-free system in characteristic $r$
exactly for every prime $r\nmid pn$ with $r\not\equiv-1\pmod{2^a}$, where $2^a$ is the $2$-part of $n$, and, when $n=2^a$, for every prime $r\nmid pn$.

\subsection{The system for \texorpdfstring{$r=5$}{r=5}}
Let $n=2^e$ with $e$ odd, $e\ge3$, and $p=n^2+n+1$. Then $n\equiv2$ or $3\pmod 5$, $n^2\equiv-1$, $n^4\equiv1$ and $p\equiv n\pmod5$,
so $p\equiv2$ or $3\pmod5$; in particular $5\nmid pn$.

\begin{proposition}\label{prop:r5system}
Let $n=2^e$ with $e\ge3$ odd, and suppose there is a non-Desarguesian flag-transitive projective plane of order $n$. Then there are
$y_0,\dots,y_{n-1}\in\F_{5^n}$ such that, with subscripts modulo $n$ and $t$ running over $\mathbb{Z}/n$, (L1$_5$) holds for every
$s\in\mathbb{Z}/n$ and (L2$_5$)--(L4$_5$) hold for $s=0,\dots,n/2-1$:
\begin{equation}\label{eq:xia125}
\begin{aligned}
&\text{(L1$_5$)}\quad y_{s+1}=y_s^5,\qquad
\text{(L2$_5$)}\quad y_s\,y_{s+n/2}=n^3,\qquad
\text{(L3$_5$)}\quad \textstyle\sum_t y_t\,y_{s+t}=n(1-p),\\
&\text{(L4$_5$)}\quad \textstyle\sum_t(-1)^t y_t\,y_{2s-t}=\bigl(y_s+y_{s+n/2}\bigr)S,\qquad S:=\sum_t(-1)^ty_t .
\end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
By \cite[Proposition~1.2]{Xia}, $p$ is prime and $H$ is a $(p,n+1,1)$ difference set, that is, an $n$th-cyclotomic difference
set in the sense of \cite{Xia}. Here $H$, written $H_{v,n}$ by Xia (there $v$ is our $p$), is the group of non-zero $n$-th powers in $\F_p$, that is, the
subgroup of order $n+1$ of $\F_p^{\times}$. Let $\chi_5$ be a $5$-adic multiplicative character of order $n$ on $\F_p$. For a primitive $n$-th root of unity
$\varpi_5\in\mathbb{C}_5$ (defined as $\mathbb{C}_3$ is) write $\chi_5(5)=\varpi_5^{\sigma_5}$. By \cite[Lemma~3.5]{Xia},
$(-1)^{\sigma_5}=\bigl((-1)^{n/2}p/5\bigr)=(p/5)=-1$, as the squares modulo $5$ are $1$ and $4$. Hence $\sigma_5$ is odd for every
choice of $\varpi_5$ (\cite[Lemma~3.5]{Xia} holds for every primitive $\varpi_5$); so $\chi_5(5)$ has order $n=2^e$, and with $\varpi_5:=\chi_5(5)$ we get $\sigma_5=1$. Since
$H=\ker\chi_5$ and $2\in H$ \cite[Lemma~4.1]{Xia}, we have $\chi_5(2)=1=\varpi_5^{0}$; the condition $2\in H$ is the case $d=2$ of Feit's condition that every
divisor $d$ of $n$ satisfies $d^{n+1}\equiv1\pmod p$ (see \cite[p.~175]{TZ}). Apply \cite[Theorem~3.4(b)]{Xia} with Xia's $q$ equal to $p$, character
order $n$, $r=5$, exponent $1$ for $\chi_5(5)$ and $0$ for $\chi_5(2)$. With $1+(n-1)p=n^3$ the resulting system is \eqref{eq:xia125}, over
$\F_{5^{n/\gcd(1,n)}}=\F_{5^n}$.
\end{proof}

As for $r=3$, we replace the norm equation by its sum. With $m:=n/2$ and $R(s):=\sum_ty_ty_{t+s}$, we have $R(-s)=R(s)$, (L3$_5$) gives $R(s)=n(1-p)$ for $s\not\equiv m$, and (L2$_5$) gives
$R(m)=n\cdot n^3=n^4$. The \emph{norm-free system in characteristic $5$} is (L1$_5$), (L3$_5$), $R(m)=n^4$, (L4$_5$) for $y\in\F_{5^n}^{\,n}$. Put
\[
\kappa:=n^2p\in\F_5 .
\]
Then $\kappa=-p$ is a non-square of $\F_5$ and $\kappa^2=p^2=-1$.

\subsection{Fourier form for \texorpdfstring{$r=5$}{r=5}}
With $\hy(\xi):=\sum_t y_t\xi^t$ for $\xi\in\mu_n\subset\overline{\F}_5$, exactly as in Proposition~\ref{prop:fourier} (now $5\nmid n$),
the norm-free system in characteristic $5$ is equivalent to
\begin{align*}
&\text{(F1$_5$)}\quad \hy(\xi^5)=\xi^5\,\hy(\xi)^5,\\
&\text{(F3$_5$)}\quad \hy(\xi)\,\hy(\xi^{-1})=\kappa\,\xi^m\ \ (\xi\ne1),\qquad \hy(1)^2=n^2,\\
&\text{(F4$_5$)}\quad \hy(\xi)\,\hy(-\xi)=\hy(-1)\,\hy(\xi^2).
\end{align*}
Indeed, (F1$_5$) is equivalent to (L1$_5$) as in Proposition~\ref{prop:fourier}, with the iterate $\hy(\xi^{5^k})=\xi^{k5^k}\hy(\xi)^{5^k}$; for (F3$_5$),
$\hy(\xi)\hy(\xi^{-1})=\sum_sR(s)\xi^s=n(1-p)\bigl(n[\xi=1]-\xi^m\bigr)+n^4\xi^m$, which is $n(n^3-1+p)\xi^m=\kappa\xi^m$ for $\xi\ne1$
(as $n^3-1=(n-1)p$) and $n(1-p)(n-1)+n^4=n^2$ at $\xi=1$. Finally, (F4$_5$) is equivalent to (L4$_5$) by the proof for (F4), word for word, since $2$ is a unit modulo $5$.
Also $S=\hy(-1)$.

\subsection{The norm-free system in characteristic \texorpdfstring{$5$}{5}}
\begin{theorem}\label{thm:r5}
Let $n=2^e$ with $e$ odd, $e\ge3$, $p=n^2+n+1$, $Q_5:=5^{n/4}$, $\xi_0\in\F_{5^n}$ of order $n$, and $\iota_5:=\xi_0^{n/4}$. The
norm-free system in characteristic $5$ has exactly $4(Q_5-1)$ solutions $y\in\F_{5^n}^{\,n}$, and $y\mapsto(\hy(\xi_0),S,\hy(1))$ is a bijection onto
\[
\{\theta'\in\F_{5^n}:\ \theta'^{\,Q_5-1}=-\iota_5\}\times\{S:\ S^2=\kappa\}\times\{n,-n\}.
\]
\end{theorem}
The first set is a coset of $\mu_{Q_5-1}$ in $\mu_{4(Q_5-1)}$; it lies in $\F_{5^n}$, as $4(Q_5-1)$ divides
$5^n-1=(Q_5-1)(Q_5+1)(Q_5^2+1)$, and it has $Q_5-1$ elements, as $x\mapsto x^{Q_5-1}$ maps $\mu_{4(Q_5-1)}$ onto $\mu_4\ni-\iota_5$. The
second set lies in $\F_{25}$.

\begin{proof}
\emph{Step 1 (the group $\mu_n$).} By the lifting-the-exponent lemma, $v_2(5^{n/4}-1)=v_2(4)+v_2(n/4)=e$, so $\mu_n\subset\F_{Q_5}$. As
$(\mathbb{Z}/2^e)^{\times}=\{\pm1\}\times\langle5\rangle$ with $\ord(5)=m/2$ and $-1\notin\langle5\rangle$, the elements of order $n$ form two
disjoint Frobenius orbits $O=\{\xi_0^{5^k}\}$ and $O^{-1}=\{\xi_0^{-5^k}\}$ ($k\bmod m/2$), exchanged by $\xi\mapsto\xi^{-1}$. Every element of
order $2^j$, $1\le j\le e-1$, has exactly two square roots $\pm\xi$ in $\mu_n$.

\emph{Step 2 (top layer).} Put $\theta':=\hy(\xi_0)$. It is non-zero by (F3$_5$). The iterate of (F1$_5$) with $k=m/2$ (so $5^k=Q_5\equiv1\pmod n$) gives
$\theta'=\xi_0^{(n/4)Q_5}\theta'^{\,Q_5}=\iota_5\,\theta'^{\,Q_5}$, as $Q_5\equiv1\pmod4$; so $\theta'^{\,Q_5-1}=-\iota_5$. Conversely, for such $\theta'$
put $\hy(\xi_0^{5^k}):=\xi_0^{k5^k}\theta'^{\,5^k}$ for $0\le k<m/2$; (F1$_5$) holds along $O$, the wrap being $\theta'=\iota_5\theta'^{\,Q_5}$. On
$O^{-1}$ put $\hy(\xi^{-1}):=\kappa\xi^m/\hy(\xi)=-\kappa/\hy(\xi)$; there is no clash as $O\cap O^{-1}=\emptyset$, (F3$_5$) between $O$ and
$O^{-1}$ holds by definition, and (F1$_5$) on $O^{-1}$ reads $-\kappa/(\xi^5\hy(\xi)^5)=\xi^{-5}(-\kappa)^5/\hy(\xi)^5$, true as $\kappa^4=1$.

\emph{Step 3 (descent, $j=e-1,\dots,1$).} Fix $S$ with $S^2=\kappa$. For $\eta=\xi^2$ of order $2^j$ put
$\hy(\eta):=\hy(\xi)\hy(-\xi)/S$ (the same for $\pm\xi$). If (F1$_5$) and (F3$_5$) hold on the layer above, then
$\hy(\eta^5)=\hy(\xi^5)\hy(-\xi^5)/S=-\xi^{10}S^4\hy(\eta)^5$, which equals $\eta^5\hy(\eta)^5=\xi^{10}\hy(\eta)^5$ because
$S^4=\kappa^2=-1$; and for $\eta\ne1$, $\hy(\eta)\hy(\eta^{-1})=[\hy(\xi)\hy(\xi^{-1})][\hy(-\xi)\hy(-\xi^{-1})]/S^2=\kappa\xi^m\cdot\kappa(-\xi)^m/\kappa
=\kappa\eta^m$. (F4$_5$) at every $\xi$ of order at least $4$ is the definition.

\emph{Step 4 (bottom).} $\hy(-1)=\hy(\iota_5)\hy(-\iota_5)/S=\kappa\iota_5^m/S=\kappa/S=S$, so the $S$ of the construction is
$\sum_t(-1)^ty_t$, as (L4$_5$) requires. (F4$_5$) at $\pm1$ is an identity; (F3$_5$) at $1$ gives $\hy(1)=\pm n$, and at $-1$ it gives
$S^2=\kappa$; (F1$_5$) holds at $1$ and at $-1$, as $n^4=1$ and $S^4=-1$.

\emph{Step 5 (count).} Every value of $\hy$ of a solution is forced by $(\theta',S,\hy(1))$: the top layer by (F1$_5$) and (F3$_5$), each
layer of Step~3 by (F4$_5$), the bottom by $S$ and $\hy(1)$. Every triple gives a solution, and $y\leftrightarrow\hy$ is a bijection. The
count is $(Q_5-1)\cdot2\cdot2$.
\end{proof}

The prime $5$ enters only in Step~1 (the orbits of $\langle5\rangle$), Step~2 (the wrap constant $\iota_5$) and Step~3, where
$S^4=-1$ is equivalent to $p^2\equiv-1\pmod 5$, the same fact that makes $\sigma_5$ odd in Proposition~\ref{prop:r5system}. The proof
uses only that $p\equiv\pm2\pmod5$ and $n=2^e\ge8$.

\begin{corollary}\label{cor:r5norm}
A sequence $y\in\F_{5^n}^{\,n}$ satisfies \eqref{eq:xia125} if and only if it solves the norm-free system in characteristic $5$ and $\Nm_5(y_0)=n^3$, where $\Nm_5(x):=x^{1+5^{n/2}}$.
\end{corollary}

\begin{proof}
(L1$_5$) gives $y_{n/2}=y_0^{5^{n/2}}$, so (L2$_5$) at $s=0$ is $\Nm_5(y_0)=n^3$. If \eqref{eq:xia125} holds, (L2$_5$) gives
$R(m)=n^4$, so $y$ solves the norm-free system in characteristic $5$, and $\Nm_5(y_0)=n^3$. Conversely, if $y$ solves the norm-free system in characteristic $5$ and
$\Nm_5(y_0)=n^3$, then (L2$_5$) holds at $s=0$, and applying (L1$_5$) gives it for every $s$, as $n^3\in\F_5$.
\end{proof}

So for $r=5$, deciding whether \eqref{eq:xia125} has a solution comes down to one norm condition on $y_0$, compared with two conditions for $r=3$
(Section~\ref{sec:xia}).

\subsection{The norm-free system in characteristic \texorpdfstring{$r$}{r}}\label{sec:L9r}
Let $n=2^an_{\mathrm{odd}}$ with $a\ge3$ and $n_{\mathrm{odd}}$ odd ($3\mid n$ is allowed when $r\ne3$), $m=n/2$, $p:=n^2+n+1$, and let $r$
be a prime with $r\nmid pn$; the layers and $\mathcal L_a$ are as in Section~\ref{sec:normfree}, now in an algebraic closure of $\F_r$.
In Theorem~\ref{thm:L9r} below, $n$, $p$ and the integer $\sigma_r$ are parameters: no plane is assumed. If a non-Desarguesian
flag-transitive plane of order $n$ exists, let $\chi_r$ be an $r$-adic character of order $n$ on $\F_p$ and write $\chi_r(r)=\varpi_r^{\sigma_r}$
for a primitive $n$-th root of unity $\varpi_r$. Then \cite[Theorem~3.4(b)]{Xia} with $\chi_r(2)=1$ gives, exactly as in the proof of
Proposition~\ref{prop:r5system}, elements $y_0,\dots,y_{n-1}$ of $\F_{r^{n/g}}$, $g=\gcd(\sigma_r,n)$, with
\[
\text{(L1$_r$)}\ y_{s+\sigma_r}=y_s^r,\quad \text{(L2$_r$)}\ y_sy_{s+m}=n^3,\quad \text{(L3$_r$)}\ \textstyle\sum_ty_ty_{s+t}=n(1-p),\quad
\text{(L4$_r$)}\ \text{as (L4$_5$)}.
\]
For $r=3$ this is \eqref{eq:xia12}; for $r=5$ and $n=2^e$ it is \eqref{eq:xia125}. As for $r=5$, (L2$_r$) gives
$R(m)=n^4$. For any integer $\sigma_r$ and $g=\gcd(\sigma_r,n)$, the \emph{norm-free system in characteristic $r$} is (L1$_r$),
(L3$_r$), $R(m)=n^4$, (L4$_r$) for $y\in\F_{r^{n/g}}^{\,n}$. With $\kappa:=n^2p\in\F_r$, this system is equivalent to (F1$_r$)
$\hy(\xi^r)=\xi^{r\sigma_r}\hy(\xi)^r$, (F3$_r$) $\hy(\xi)\hy(\xi^{-1})=\kappa\xi^m$ ($\xi\ne1$), $\hy(1)^2=n^2$, and (F4$_r$)
$\hy(\xi)\hy(-\xi)=\hy(-1)\hy(\xi^2)$,
by the computation of the Fourier form for $r=5$ above with $5$ replaced by $r$ (and $\sigma_5=1$ by $\sigma_r$). (F3$_r$) at $-1$ gives $S^2=\kappa$.

\begin{theorem}\label{thm:L9r}
Let $n=2^an_{\mathrm{odd}}$ with $a\ge3$, let $r$ be a prime with $r\nmid pn$ and $r\not\equiv-1\pmod{2^a}$, and let $\sigma_r$ be any integer. The orbits of
$\xi\mapsto\xi^r$ on $\mathcal L_a$ come in pairs $\{O,O^{-1}\}$ with $O\ne O^{-1}$; for each pair
$i\in I_r$ let $L_i$ be the common length of $O$ and $O^{-1}$, so that $\sum_iL_i=n/4$.
\begin{enumerate}
\item[(i)] If $(-1)^{\sigma_r}\ne(p/r)$, the norm-free system in characteristic $r$ has no solution.
\item[(ii)] If $(-1)^{\sigma_r}=(p/r)$, it has exactly $4\prod_{i\in I_r}(r^{L_i}-1)$ solutions.
\end{enumerate}
\end{theorem}

For $r=3$ and $\sigma_r$ a divisor of $n$, this is Theorem~\ref{thm:normfree} with Proposition~\ref{prop:allsigma} ($\kappa=1$ and $(p/3)=1$ when $n\equiv2\pmod3$,
so case (ii) is the case of even $\sigma$); for $r=5$ and $n=2^e$, $e$ odd,
there is one pair, of length $n/4$, and the count is the $4(Q_5-1)$ of Theorem~\ref{thm:r5}.

\begin{corollary}\label{cor:L9r}
Let $p$ be prime, as it is when a non-Desarguesian flag-transitive plane of order $n$ exists. For every prime $r\nmid pn$,
Xia's shift $\sigma_r$ satisfies $(-1)^{\sigma_r}=\bigl((-1)^{n/2}p/r\bigr)=(p/r)$ by \cite[Lemma~3.5]{Xia}. The argument before Theorem~\ref{thm:C} shows that this needs only that $p$ is prime. Thus the sign condition of Theorem~\ref{thm:L9r}(ii) and of Proposition~\ref{rem:L9r-minus1} holds. Hence the norm-free system in characteristic $r$ is solvable for every $r\not\equiv-1\pmod{2^a}$, and, by
Proposition~\ref{rem:L9r-minus1}, for every $r$ when $n=2^a$. As this system is (L1$_r$)--(L4$_r$) with its norm equation (L2$_r$)
replaced by the single consequence $R(m)=n^4$, no argument built on one such system without its norm equation can exclude a plane.
\end{corollary}

\begin{proof}[Proof of Theorem~\ref{thm:L9r}]
We follow the proof of Theorem~\ref{thm:normfree} with $3$ replaced by $r$, and list the changes.

\emph{Step 1.} For $a\ge3$, $-1\in\langle r\rangle\bmod 2^a$ only if $r\equiv-1\pmod{2^a}$: write $r=\varepsilon5^c$ in
$(\mathbb Z/2^a)^\times=\{\pm1\}\times\langle5\rangle$; $r^k=-1$ forces $k$ odd and $2^{a-2}\mid ck$, so $2^{a-2}\mid c$ and $r=\varepsilon=-1$.
Hence no top orbit is self-inverse.

\emph{Step 2.} On an orbit of length $L$, (F1$_r$) gives $\hy(\rho^{r^k})=\rho^{\sigma_rkr^k}\hy(\rho)^{r^k}$ and the wrap
$\hy(\rho)^{r^L-1}=\rho^{-\sigma_rLr^L}$: $r^L-1$ choices; (F3$_r$) defines $\hy$ on $O^{-1}$, and (F1$_r$) holds there as $\kappa^r=\kappa$.

\emph{Step 3.} For $\xi$ in layer $j$, $1\le j\le a-1$, put $\hy(\xi):=S^{-1}\hy(\eta)\hy(-\eta)$ ($\eta^2=\xi$). On the layer below, (F1$_r$)
becomes $\hy(\xi^r)=(-1)^{\sigma_r}S^{r-1}\xi^{r\sigma_r}\hy(\xi)^r$, and $S^{r-1}=\kappa^{(r-1)/2}=(\kappa/r)=(p/r)$ by Euler's criterion,
for both roots $S$. So the descent closes if and only if $(-1)^{\sigma_r}=(p/r)$; otherwise the forced values give
$\hy(\xi^r)=-\hy(\xi^r)$ at layer $a-1$, so $\hy(\xi^r)=0$, contradicting (F3$_r$). This proves (i). (F3$_r$) passes down as
$S^{-2}\kappa\eta^m\cdot\kappa(-\eta)^m=\kappa\xi^m$, and $\hy(-1)=S$ is consistent, as in Step~3 of the proof of
Theorem~\ref{thm:normfree}: now $\prod_{\zeta\in\Xi_a}\hy(\zeta)=(-\kappa)^{2^{a-2}}=S^{2^{a-1}}$; (F1$_r$) at $-1$ is again $(-1)^{\sigma_r}S^{r-1}=1$,
which is, in Fourier form, the argument by which Xia proves \cite[Lemma~3.5]{Xia}.

\emph{Step 4.} (E1) reads $f(\alpha^2)=P(\alpha)f(\alpha)$ with $P(\alpha):=S^{-1}\hy(-\alpha)=\kappa^{-2^{a-2}}\prod\hy(\rho)$, the product
over $\rho\in\mathcal L_a$ with $\rho^{2^{a-1}}=-\alpha$; it does not depend on $S$. Further $f(1)=\pm n$, (E2) $f(\alpha^r)=\alpha^{r\sigma_r}f(\alpha)^r$,
(E3) $f(\alpha)f(\alpha^{-1})=\kappa\alpha^m$, and $P(\alpha^r)=\alpha^{r\sigma_r}P(\alpha)^r$, $P(\alpha)P(\alpha^{-1})=\alpha^m$.

\emph{Step 5.} The group $G$ is defined with $r$ in place of $3$; $\kappa$ cancels in $\tau f/f$, and on a self-inverse orbit one takes a
root of $f(\alpha)^{1+r^h}=\kappa\alpha^{m-\sigma_rhr^h}$.

\emph{Steps 6 and 7} involve no constant and no $\sigma_r$ and go through word for word; in the homogeneous descent
$\lambda(\xi^r)=s_0^{r-1}\lambda(\xi)^r=\lambda(\xi)^r$ for both $s_0=\lambda(-1)=\pm1$, as $r-1$ is even.
\end{proof}

\begin{proposition}[$r\equiv-1\pmod{2^a}$]\label{rem:L9r-minus1}
Let $n=2^a$ with $a\ge3$, let $r$ be a prime with $r\nmid p$ and $r\equiv-1\pmod{2^a}$, and let $\sigma_r$ be any integer. If $(-1)^{\sigma_r}\ne(p/r)$, the
norm-free system in characteristic $r$ has no solution; if $(-1)^{\sigma_r}=(p/r)$, it has exactly $4(r+1)^{n/4}$ solutions.
\end{proposition}

\begin{proof}
Every top orbit is $\{\rho,\rho^{-1}\}$, as $\rho^r=\rho^{-1}$; (F1$_r$) at $\rho$ and (F3$_r$) give
$\hy(\rho)^{1+r}=\kappa\rho^{m-r\sigma_r}$, with $r+1$ roots, and (F1$_r$) at $\rho^{-1}$ (the wrap) follows as
$\rho^{m(r-1)}=1$. Step~3 of the proof of Theorem~\ref{thm:L9r} does not use Step~1, so the first claim follows as in that proof. In the
second case layers $a-1,\dots,1$ are determined by the $n/4$ top orbits and by $S$, with $S^2=\kappa$, and layer $0$ is $\{1\}$,
where $\hy(1)=\pm n$. So there are $(r+1)^{n/4}\cdot2\cdot2$ solutions.
\end{proof}
For $r\equiv-1\pmod{2^a}$ and $n_{\mathrm{odd}}>1$ we make no claim.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, steered by the author in a continuous critical dialogue with Google's Gemini, Anthropic's Claude and OpenAI's ChatGPT. The author takes full responsibility for the paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}